\documentclass[11pt,a4paper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Weighted Disjoint Triples: Tight Tensor-Rank Exponents and Applications to Multilinear Coefficient Summation},pdfauthor={G. V. Sumukha Bharadwaj},pdfkeywords={Weighted disjoint triples; tensor rank; matrix multiplication; multilinear coefficient summation}}
\usepackage{enumitem,array,tabularx}
\setlist{itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\F}{\mathbb F}
\newcommand{\MLC}{\operatorname{MLC}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\rank}{\operatorname{R}}
\newcommand{\ind}[1]{\mathbf 1\{#1\}}
\newcommand{\poly}{\operatorname{poly}}
\newcommand{\ssets}{\mathcal S}
\title{Weighted Disjoint Triples:\\ Tight Tensor-Rank Exponents and Applications\\ to Multilinear Coefficient Summation}
\author{G. V. Sumukha Bharadwaj\\[3pt]\normalsize The Institute of Mathematical Sciences, Chennai, India}
\date{}
\begin{document}
\maketitle

\begin{abstract}
How hard is it to sum products of three weights over pairwise disjoint sets? Bj\"orklund, Kaski and Kowalik~\cite{BKK} linked fast trilinear algorithms for this problem to fast matrix multiplication. We determine the precise rank exponent for each fixed choice of the three set sizes. Write $\omega$ for the matrix multiplication exponent over a fixed field $\F$.

\smallskip\noindent\textbf{Exact tensor-rank exponents.}
Let $D_{n,\ell}$ be the disjointness tensor of three $\ell$-sets in an $n$-element universe. Write $R$ and $\widetilde R$ for ordinary and asymptotic rank. For every fixed $p\ge1$,
\[
 R_{\F}(D_{n,2p})=n^{p\omega+o(1)},\qquad
 \widetilde R_{\F}(D_{n,2p})=n^{p\omega+o(1)}.
\]
Thus a rank bound $O(n^{p\tau})$ for even one fixed size $2p$ implies $\omega\le\tau$. For size $2p+1$ the common exponent is $1+p\omega$ outside characteristic two and the rectangular exponent $\omega_\F(p+1,p,p)$ in characteristic two. We give a formula for unequal sizes as well. An invertible change of basis exposes independent matrix products inside the tensor.

\smallskip\noindent\textbf{Weighted disjoint triples.}
For weights supported on sets of size at most $\ell$, we give a deterministic algorithm using
\[
 2^{O(\ell)} n^{(\omega+\eta)\lfloor\ell/2\rfloor+(\ell\bmod 2)}
\]
field operations for fixed $\eta>0$. This matches the rank exponent for even sizes and, outside characteristic two, for odd sizes. Using the estimates of Amanov, van den Berg and Zuiddam~\cite{AvdBZ} for both algorithms, we improve the leading exponent in the general bound of Bj\"orklund, Kaski and Kowalik~\cite{BKK} from $4\ell/3$ to $9\ell/8$, up to rounding and arbitrarily small slack.

\smallskip\noindent\textbf{Multilinear coefficient summation.}
Given a division-free arithmetic circuit of size $s$, we deterministically sum the coefficients of its degree-$k$ multilinear monomials in
\[
 2^{O(k)}n^{(\omega/6+\varepsilon)k}(s+n)^{O(1/\varepsilon)}
\]
field operations for fixed $0<\varepsilon\le1$. Earlier algorithms of Arvind et al.~\cite{ACDM}, Pratt~\cite{Pratt}, and Bharadwaj and Raja~\cite{BR} have leading coefficient $1/2$ in the exponent of $n$ in their respective models. Access to internal gates lets us improve this coefficient over every fixed field for sufficiently small $\varepsilon$. Our algorithm uses nonpolynomial space.
\end{abstract}


\newpage
\section{Introduction}
A recurring task in exact counting is to construct an object from several smaller objects whose supports must be disjoint. For example, three collections of pairwise disjoint hyperedges can be combined into a larger matching only if the three unions of vertices are pairwise disjoint. Similarly, when three homogeneous polynomials are multiplied, the product of a multilinear monomial from each factor remains multilinear exactly when their variable supports are pairwise disjoint. These two examples lead to the same algebraic problem.

Let $[n]=\{1,\ldots,n\}$ and $\binom{[n]}{d}$ denote its $d$-element subsets. Let $a,b,c$ be three weight functions on subsets of $[n]$ with cardinality at most $\ell$. Each function may encode a different collection of partial solutions, and its weight at a set is the total weight of the partial solutions with that support. Missing sets have weight zero. We wish to evaluate
\[
 \Delta(a,b,c)=
 \sum_{\substack{A,B,C\\ A\cap B=A\cap C=B\cap C=\varnothing}}
 a(A)b(B)c(C).
\]
The order of the triple is significant. The functions need not coincide: they can encode, for instance, the left, middle and right portions of a path, or three different polynomial factors. If all weights are zero or one, the expression counts compatible triples from the respective families. Arbitrary field weights allow cancellations and multiplicities.

The special case of two-element sets illustrates the central question. Bj\"orklund, Kaski and Kowalik~\cite{BKK} gave an algorithm with the exponent of square matrix multiplication. Could a different trilinear decomposition do better? We prove that a decomposition over $\F$ with $O(n^\tau)$ terms would itself imply $\omega\le\tau$. Here $\omega=\omega_\F$ is the square matrix multiplication exponent over $\F$. This converse holds separately at every fixed even set size, with the appropriate scaling. It explains why matrix multiplication enters the algorithm and gives a way to recognize its exponent in a purely set-theoretic tensor.

\subsection{Earlier bounds and the question of optimality}
\paragraph{Algorithms for explicit weights.}
Bj\"orklund, Kaski and Kowalik (BKK)~\cite{BKK} introduced the weighted disjoint-triples problem for three integer-valued functions on $\binom{[n]}{\ell}$ with fixed $\ell$. They gave the first general algorithm below the meet-in-the-middle exponent $3\ell/2$~\cite{BKK}. The general algorithm in~\cite{BKK} uses square and rectangular matrix multiplication together with symmetric-difference strata and linear systems. With the estimates used in~\cite{BKK}, its leading exponent is $1.364112\ell$. The same paper~\cite{BKK} gives improved exponents $\omega$, $\omega+1$, and $2\omega$ for $\ell=2,3,4$, respectively, and identifies extending these special cases as an interesting direction.

\paragraph{What was known in the reverse direction?}
In a trilinear decomposition, each term is a product of three linear forms, one in each input family. Rank counts the smallest number of such terms. BKK~\cite{BKK} prove that if, for \emph{every} constant $\ell$, there are trilinear algorithms over the integers of rank
\[
 O\!\left(n^{3\ell(1/2-\tau)+c}\right)
\]
with $\tau>0$ and $c\ge0$ independent of $\ell$, then $\omega\le3-\tau$. This implication relates a saving over a whole family to a saving in matrix multiplication. It leaves open what a bound for a \emph{single} size implies, and which exponent is necessary for that size.

\paragraph{The fixed-size question.}
Write $D_{n,\ell}$ for the coefficient tensor of the weighted sum on three families of $\ell$-sets and $R_\F$ for tensor rank over $\F$. If $R_{\F}(D_{n,2p})=O(n^\beta)$ for one fixed $p\ge1$, then $\omega_\F\le\beta/p$. Conversely, every exponent above $p\omega_\F$ is achievable. For example, for four-element sets the exponent is exactly $2\omega_\F$. A rank bound $O(n^{4.4})$ over $\F$ would give $\omega_\F\le2.2$. The statement is about a family of tensors as $n$ grows, with no assumption on the ranks at other set sizes.

\paragraph{A different regime.}
The balanced tripartitioning tensor of Bj\"orklund, Kaski, Koana and Nederlof~\cite{BKKN} corresponds to triples of $\ell$-sets partitioning an entire universe of size $3\ell$. Their Kronecker-scaling results~\cite{BKKN} address a regime in which $\ell$ grows with the universe. Our rank characterization fixes the three set sizes and lets $n$ tend to infinity. Consequently, it does not yield their desired low-rank bound for balanced tripartitioning or the associated permanent improvements~\cite{BKKN}.

\subsection{Earlier algorithms for multilinear coefficient summation}
A related problem in arithmetic circuit complexity is multilinear coefficient summation. For a polynomial $f\in\F[x_1,\ldots,x_n]$, let $x_A=\prod_{i\in A}x_i$ and let $[x_A]f$ denote its coefficient in $f$. The $(k,n)$-MLC problem asks for
\begin{equation}\label{eq:mlc}
 \MLC_k(f)=\sum_{A\in\binom{[n]}{k}}[x_A]f,
\end{equation}
given a division-free arithmetic circuit of size $s$ computing $f$. In the homogeneous case this is the sum of all multilinear coefficients. The degree-$k$ requirement also makes sense for nonhomogeneous inputs. The sum can be zero even if many of the coefficients are nonzero, because cancellation is possible. The problem is therefore different from detecting a multilinear monomial.

\paragraph{From group algebras to coefficient extraction.}
Koutis and Williams~\cite{KW} obtained the meet-in-the-middle exponent over $\mathbb F_2$ (see also the comparison in~\cite[Section 1]{ACDM}). Arvind, Chatterjee, Datta and Mukhopadhyay~\cite[Theorem 1.8]{ACDM} use a Hadamard product with the elementary symmetric polynomial
\[
 e_{n,k}(x)=\sum_{|A|=k}x_A.
\]
Coefficientwise multiplication by $e_{n,k}$ retains precisely the desired monomials. For general arithmetic circuits of size $s$, the deterministic algorithm of~\cite[Theorem 1.8]{ACDM} runs in time $n^{k/2}s^{O(\log k)}$ up to polynomial factors. The journal theorem covers the rationals and finite fields~\cite[Theorem 1.8]{ACDM}. Bharadwaj and Raja~\cite{BR} obtain an all-field, polynomial-space inclusion--exclusion algorithm in $2^{O(k)}n^{k/2}s^{O(1)}$ time.

\paragraph{Power-sum evaluation and the cost of black-box access.}
Independently, Pratt~\cite[Section 1 and Theorem 6]{Pratt} uses the power-sum decomposition of Lee~\cite{Lee}. For a homogeneous degree-$k$ form $g$ over $\mathbb C$, the differential operator $e_{n,k}(\partial)$ gives exactly $\MLC_k(g)$. Each squarefree derivative kills every other degree-$k$ monomial. A representation of $e_{n,k}$ as a sum of powers of linear forms converts this functional into a weighted sum of evaluations of $g$. Indeed, for $u\in\mathbb C^n$,
\[
 (u_1\partial_1+\cdots+u_n\partial_n)^k g=k!\,g(u).
\]
This gives an exact algorithm~\cite{Pratt} using at most $\sum_{j=0}^{\lfloor k/2\rfloor}\binom nj$ evaluations. Pratt~\cite{Pratt} also proves that the optimal query count in this model equals the Waring rank of $e_{n,k}$, the least number of $k$th powers needed. Together with Lee's bounds~\cite{Lee} it is $\Theta(n^{\lfloor k/2\rfloor})$ for fixed $k$.

\paragraph{Where circuit access helps.}
A single evaluation of the input reveals one value of $f$. Inspecting the circuit also lets us evaluate the low-degree factors computed at its internal gates. We extract coefficients from three smaller products and use disjoint triples to combine them. Pratt's query bound~\cite{Pratt} concerns unrestricted homogeneous forms, whereas our running time depends on the size of the supplied circuit.

\subsection{Our results}
The following statements summarize the contributions. Theorems in subsequent sections specify the full computational model and parameter dependence.

\begin{enumerate}[label=\textbf{(\arabic*)}]
\item \textbf{Exact tensor-rank exponents.} Sharpening the implication of~\cite{BKK}, Theorem~\ref{thm:rank} characterizes the rank and asymptotic rank of the disjoint-triples tensor for fixed arbitrary prescribed set sizes. Corollary~\ref{cor:equal} gives the equal-size case. For even $\ell=2p$, both ranks grow as $n^{p\omega+o(1)}$; for odd $\ell=2p+1$ in characteristic other than two, they grow as $n^{1+p\omega+o(1)}$. In characteristic two the odd-size exponent is $\omega(p+1,p,p)$, defined in Section~\ref{sec:rank}. These statements show that the leading square-block exponent is optimal for trilinear rank in the specified even-size and non-characteristic-two cases. The numerical consequences of a square lower bound $\omega\ge9/4$ are discussed separately~\cite{OAI94}.
\item \textbf{A uniform algorithm for weighted disjoint triples.} For any fixed field $\F$ and accuracy $\eta>0$, Theorem~\ref{thm:wdt} gives
\[
 2^{O(\ell)}n^{\ell+(\omega-2+\eta)\lfloor\ell/2\rfloor}
 =2^{O(\ell)}n^{(\omega+\eta)\lfloor\ell/2\rfloor+(\ell\bmod2)}
\]
field operations, where $\omega$ is the square matrix multiplication exponent over $\F$. The method supports unequal cardinalities and uses only addition, subtraction and multiplication. Setting $\ell=2,3,4$ recovers the three special-case exponents of BKK~\cite{BKK}, with the usual arbitrarily small slack. For general $\ell$, using $\omega\le9/4$ as reported by Amanov, van den Berg and Zuiddam~\cite{AvdBZ}, its leading exponent is $1.125\ell$ up to slack and rounding.

\item \textbf{Multilinear coefficient summation beyond meet-in-the-middle.} Theorem~\ref{thm:main} gives a deterministic algorithm for general size-$s$ division-free arithmetic circuits using
\[
 2^{O(k)}n^{(\omega/6+\varepsilon)k}(s+n)^{O(1/\varepsilon)}.
\]
Compared with~\cite{ACDM,Pratt,BR}, this lowers the leading coefficient of $k$ for sufficiently small $\varepsilon$. For fixed $0<\varepsilon\le1$, the exponent of the polynomial factor is independent of $k$. Since Strassen's algorithm~\cite{Strassen} gives $\omega\le\log_2 7<3$, the coefficient of $k$ can be made strictly less than $1/2$ even without relying on recent matrix multiplication results. The all-field upper bound $\omega\le9/4$ gives a leading exponent approaching $3k/8$. The algorithm stores coefficient tables, and we do not obtain polynomial space.
\item \textbf{Exact counting applications.} Section~\ref{sec:apps} gives direct algorithms for weighted set packings, position-weighted simple paths and cycles, and weighted injective embeddings of trees, forests and bounded-treewidth patterns. Set packing benefits from the improvement to the general BKK primitive~\cite{BKK}. For ordinary graph counting, the homomorphism approach of Curticapean, Dell and Marx~\cite{CDM} gives better leading exponents for sparse patterns. Our graph-counting results are direct alternative algorithms with explicit field and parameter dependence.
\end{enumerate}

\subsection{Overview of the proofs}
\paragraph{From local collisions to a matrix product.}
Introduce Boolean indicators $x_i,y_i,z_i$ for membership of element $i$ in $A,B,C$. The polynomial $1-x_i y_i-y_i z_i-z_i x_i+2x_i y_i z_i$ equals one precisely when at most one of the indicators is one. Its product over the universe is the disjointness indicator. To expand this product, choose one of five labelled summands for each element. The resulting choices are encoded by five disjoint sets $S,P,Q,R,T$ partitioning the universe. The constant choices in $S$ impose no constraint. Each of $P,Q,R$ imposes membership in a pair of input sets, while $T$ imposes membership in all three.

Summing over the original weight functions gives three upper zeta transforms, which evaluate the aggregate weight of supersets of a given set. For fixed $T$, the three transform arguments are $P\cup R\cup T$, $P\cup Q\cup T$, and $Q\cup R\cup T$. Their overlap structure is cyclic, so a contribution with fixed witness sizes is exactly the trace of three matrices. Each index participates in two transforms. The constraints that the transform arguments have size at most $\ell$ bound the smallest of the three index sizes by $\lfloor\ell/2\rfloor$. Multiplying suitable square blocks then yields the desired bound.

\paragraph{Recovering matrix multiplication from weighted triples.}
The same upper zeta transformation is invertible on the space of independent weight variables indexed by sets of size at most a fixed bound. This matters for the lower bound: transformed variables can be specialized independently. We select their supports using transversals of disjoint groups of ground elements. An element chosen by only one family cannot occur in a surviving term of the collision expansion. Consequently the shared indices must match. The surviving trilinear form becomes a direct sum of independent rectangular matrix multiplication tensors. Strassen's asymptotic spectrum theorem~\cite{StrassenSpectrum,Spectrum} gives the exact asymptotic rank of a direct sum of identical tensors. Finally, private dummy elements embed the at-most-size tensor into the exact-size tensor. This supplies a lower bound for every feasible size tuple, and the trace algorithm provides the matching upper bound.

\paragraph{From circuits to three coefficient tables.}
First, homogenize the input circuit to degree $k$~\cite{Strassen73,SY}. Apply homogeneous depth reduction~\cite{VSBR,AJMV,CKSV}, and expand the high-degree part of the circuit only, until each retained factor has degree at most a threshold proportional to $\varepsilon k$. The bottom factors remain circuits. A standard argument in homogeneous depth reduction~\cite{CKSV} bounds the number of products by a polynomial in the input size whose exponent depends on $1/\varepsilon$.

Group the retained factors in each product into three nearly equal-degree polynomials, of degrees around $k/3$. Compute their squarefree coefficient tables by Boolean evaluations and inclusion--exclusion. Every multilinear contribution of their product is now precisely a triple of disjoint supports, so apply weighted disjoint triples. In the worst balanced case the matrix dimension is approximately $n^{k/6}$, explaining the leading coefficient $\omega/6$.

\paragraph{Organization.} Section~\ref{sec:prelim} fixes notation and the arithmetic model. Section~\ref{sec:wdt} proves the weighted-triples algorithm. Section~\ref{sec:rank} derives the tensor-rank characterization. Section~\ref{sec:mlc} proves the circuit algorithm, followed by exact counting applications in Section~\ref{sec:apps}. The final section describes AI assistance.

\section{Preliminaries}\label{sec:prelim}
\subsection{Sets, weights, and arithmetic circuits}
Let $[n]=\{1,\ldots,n\}$, $n\ge2$, and write $\ssets_{\le\ell}(n)=\{A\subseteq[n]:|A|\le\ell\}$. A family of sets may be specified by a weight function defined only on that family. We extend it to a function on all subsets: whenever a set is absent from the prescribed family, its weight is defined to be zero. This convention permits a sum over the whole power set without changing the answer. It also permits weights equal to zero within the prescribed family. For example, a function on the edges of a graph can be extended to all subsets of vertices by assigning zero to nonedges and to sets whose size differs from two.

For a statement $E$, the indicator $\ind{E}$ is the field element $1$ when $E$ is true and $0$ otherwise. Its value is determined by the sets or other data occurring in $E$. We identify integers with their images in the ground field $\F$. In particular, a coefficient $2$ in a polynomial identity vanishes in characteristic two. Empty products have value $1$.

We count additions, subtractions and multiplications over a fixed field $\F$, and allow arbitrary constants in that field. Arithmetic circuits are directed acyclic graphs with variable and constant input gates, addition and multiplication gates, and a designated output gate. Circuits are commutative and division-free. Size counts gates and wires, so replacing unbounded fan-in gates by binary gates has linear cost. A homogeneous polynomial of degree $d$ has every nonzero monomial of total degree $d$; the zero polynomial may be assigned a formal homogeneous degree. All polynomial identities are formal, including over finite fields. We regard $\F$ and the positive accuracy parameters $\eta,\varepsilon$ as fixed. Constants hidden in asymptotic notation may depend on them but are independent of the input parameters. For the fixed-set-size rank results, constants may also depend on the prescribed sizes. The exponent in a bound $S^{O(1/\varepsilon)}$ arising from circuit decomposition has an absolute implied constant.

Combinatorial operations such as enumerating sets, comparing and taking unions of sets represented by sorted lists, and locating entries in tables indexed by such sets can be performed with polynomial overhead in $\ell$ and $\log n$ per entry. For example, lexicographic subset indices with a cardinality offset give an explicit array of length $\sum_{d=0}^{\ell}\binom nd$. The stated arithmetic bounds do not count the representation length of field elements. Section~\ref{sec:bits} discusses exact integer counting for the direct combinatorial algorithms.

\subsection{Matrix multiplication and tensor rank}
Consider two matrices $U=(u_{ij})$ and $V=(v_{jk})$ of size $N\times N$. Their product has entries $(UV)_{ik}=\sum_{j=1}^N u_{ij}v_{jk}$. Computing every entry by its defining dot product takes $O(N^3)$ field operations. A bilinear algorithm computes linear forms in the entries of $U$ and, separately, in the entries of $V$, multiplies selected pairs of these forms, and expresses each output entry as a linear combination of the resulting products. Its number of bilinear products is the relevant rank parameter.

For clarity, a trilinear form in three groups of independent variables $\mathbf{x}$, $\mathbf{y}$ and $\mathbf{z}$ can be written as $\sum_{i,j,k}t_{ijk}x_i y_j z_k$. Its coefficient array $T=(t_{ijk})$ is a three-way tensor. The tensor rank $\rank_\F(T)$ is the least integer $R$ for which the form admits a representation
\[
 \sum_{h=1}^{R}L_h(\mathbf{x})M_h(\mathbf{y})N_h(\mathbf{z}),
\]
where $L_h,M_h,N_h$ are linear forms over $\F$ in their respective variable families. For matrix multiplication, the tensor is the trilinear form
\[
 M_N(U,V,W)=\tr(UVW)=\sum_{i,j,k=1}^N u_{ij}v_{jk}w_{ki}.
\]
The trace of a square matrix is the sum of its diagonal entries. The coefficient of $w_{ki}$ is $(UV)_{ik}$. Thus a rank decomposition of $M_N$ supplies a bilinear algorithm for $UV$: take the coefficient of each $w_{ki}$ in the decomposition. Conversely, expressing the outputs of a bilinear algorithm in terms of its bilinear products gives precisely such a rank decomposition. This establishes equality between tensor rank and the minimum number of bilinear products, while the total arithmetic cost also includes the linear combinations.

Define the square matrix multiplication exponent $\omega=\omega_\F$ by
\[
 \omega=\inf\{\gamma: \rank_\F(M_N)=O(N^\gamma)\}.
\]
The flattening of $M_N$ with the $U$ variables on one side has matrix rank $N^2$: the coefficient rows indexed by $u_{ij}$ have disjoint nonempty supports on the pairs $(v_{jk},w_{ki})$. Each rank-one tensor contributes a matrix of rank at most one, so $\omega\ge2$. The naive expansion gives $\omega\le3$. Since $\omega$ is defined as an infimum, we use algorithms of exponent $\omega+\eta$ for arbitrary fixed $\eta>0$ and do not assume that the infimum is attained by a single algorithm. Lemma~\ref{lem:mm} explains how to account for the linear operations as well.

\begin{lemma}[Fixed-field matrix multiplication]\label{lem:mm}
For every fixed $\eta>0$, there is a fixed bilinear algorithm over $\F$ whose recursive use multiplies square $N\times N$ matrices in $O(N^{\omega+\eta})$ field operations. The rank of the corresponding matrix multiplication tensor is also $O(N^{\omega+\eta})$.
\end{lemma}
\begin{proof}
By the definition of $\omega$, fix a sufficiently large constant integer $B\ge2$ and a rank-$R$ decomposition of multiplication of $B\times B$ matrices such that $\log_B R<\omega+\eta/2$. This decomposition is a finite collection of linear forms and constants in $\F$. The constants in the following recursion bounds may depend on the fixed base dimensions $B$ and $R$. Recursing on $B\times B$ blocks gives $R$ subproblems of side length $N/B$ and $O(N^2)$ field operations for the linear transformations at each node of side length $N$. For powers of $B$ this gives $O(N^{\log_B R}\log(2N))$ operations because $R\ge B^2$; the logarithm is absorbed by $N^{\eta/2}$. Padding to the next power of $B$ increases the side length by at most a constant factor. The rank bound follows by tensor powers of the fixed decomposition and restriction by padding. No search for a decomposition is performed on an input instance.
\end{proof}
This is a fixed-field, fixed-accuracy guarantee. It does not construct an optimal bilinear base algorithm from an arbitrary presentation of a field. For a fully specified elementary routine one may use Strassen's seven-product algorithm~\cite{Strassen}, which works over every field and gives the bound with $\omega$ replaced by $\log_2 7$. The only constants needed in that implementation lie in the prime subfield. Whenever we use the abstract exponent, the base algorithm of Lemma~\ref{lem:mm} is fixed in advance.

\section{The weighted disjoint-triples algorithm}\label{sec:wdt}
\begin{definition}[Weighted disjoint triples]
Let $a,b,c:\ssets_{\le\ell}(n)\to\F$, extended by zero to all subsets. Define
\begin{equation}\label{eq:wdt}
\Delta(a,b,c)=\sum_{\substack{A,B,C\subseteq[n]\\ A\cap B=A\cap C=B\cap C=\varnothing}}a(A)b(B)c(C).
\end{equation}
The weights are given as explicit tables (possibly with zeros represented by absence). In particular, the prescribed families may have different set sizes.
\end{definition}
\begin{theorem}[Weighted disjoint-triple algorithm]\label{thm:wdt}
For every fixed field $\F$, every fixed $\eta>0$ and integers $0\le\ell\le n$, the functional~\eqref{eq:wdt} is computable deterministically using
\begin{equation}\label{eq:wdt-time}
2^{O(\ell)} n^{(\omega+\eta)\lfloor \ell/2\rfloor+(\ell\bmod 2)}
\end{equation}
field operations, where $\omega=\omega_\F$. In particular, the bound is at most $2^{O(\ell)}n^{(\omega+\eta)\ell/2}$. For $\ell=0$, the cost is constant.
\end{theorem}
The naive algorithm enumerates up to $\bigl(\sum_{d=0}^{\ell}\binom nd\bigr)^3$ triples, tests disjointness and sums products of weights. This costs $2^{O(\ell)}n^{3\ell}$ field operations, with polynomial set-operation overhead. Our goal is to replace the enumeration of input triples by a much smaller family of inclusion--exclusion terms and then evaluate that family by matrix multiplication.

\subsection{The disjointness indicator}
Fix three subsets $A,B,C$ of $[n]$. For each $i\in[n]$ put
\[
 x_i=\ind{i\in A},\qquad y_i=\ind{i\in B},\qquad z_i=\ind{i\in C}.
\]
The sets are pairwise disjoint if and only if, for every $i$, at most one of $x_i,y_i,z_i$ is one. Consider the local polynomial
\begin{equation}\label{eq:local}
 L_i=1-x_i y_i-y_i z_i-z_i x_i+2x_i y_i z_i.
\end{equation}
The first term starts with the assumption of no collision. The three negative terms remove assignments exhibiting the three possible pairwise collisions. If all three memberships are one, all three negative terms contribute, giving $1-3=-2$. Adding $2x_i y_i z_i$ corrects precisely this last assignment.

\begin{center}
\begin{tabular}{cccc}
\toprule
Number of memberships & $x_i y_i+y_i z_i+z_i x_i$ & $x_i y_i z_i$ & $L_i$\\
\midrule
0 & 0 & 0 & 1\\
1 & 0 & 0 & 1\\
2 & 1 & 0 & 0\\
3 & 3 & 1 & 0\\
\bottomrule
\end{tabular}
\end{center}
The calculation is an integer identity on Boolean inputs, so it holds in every field. In characteristic two the coefficient of the final term becomes zero and all three minus signs become plus signs. The resulting polynomial is still the correct indicator.

Define $I(A,B,C)$ to be one if the sets are pairwise disjoint and zero otherwise. By the preceding observation,
\begin{equation}\label{eq:global}
 I(A,B,C)=\prod_{i=1}^n L_i.
\end{equation}
If any element occurs in at least two input sets, the corresponding factor vanishes. If no collision occurs, every factor is one.

\subsection{Encoding the expansion using five sets}
We first treat the $x_i,y_i,z_i$ as formal symbols and expand the product in~\eqref{eq:global}. Before any simplification, there are $5^n$ labelled choices of summands: one choice from each of the five positions in $L_i$. In characteristic two the common-membership summand is zero, but it can still be included in this formal indexing.

For each such choice, define five sets $S,P,Q,R,T$ by the following rule.
\begin{center}
\begin{tabular}{cll}
\toprule
Set & Element $i$ belongs to it if we selected & Membership required\\
\midrule
$S$ & $1$ & None\\
$P$ & $-x_i y_i$ & $i\in A\cap B$\\
$Q$ & $-y_i z_i$ & $i\in B\cap C$\\
$R$ & $-z_i x_i$ & $i\in C\cap A$\\
$T$ & $2x_i y_i z_i$ & $i\in A\cap B\cap C$\\
\bottomrule
\end{tabular}
\end{center}
These are the sets encoding a single labelled term of the expansion. They are pairwise disjoint and their union is $[n]$, because exactly one summand of $L_i$ is selected for every $i$. Conversely, any ordered partition of $[n]$ into five possibly empty sets specifies one labelled choice. For example, if $n=3$ and $S=\{2\}$, $P=\{1\}$, $T=\{3\}$, and $Q=R=\varnothing$, the selected term is $(-x_1y_1)\cdot1\cdot(2x_3y_3z_3)$.

For a general choice, collect the signs and scalar coefficients. The corresponding term is
\begin{align*}
 &(-1)^{|P|+|Q|+|R|}2^{|T|}
 \left(\prod_{i\in P}x_i y_i\right)
 \left(\prod_{i\in Q}y_i z_i\right)
 \left(\prod_{i\in R}z_i x_i\right)
 \left(\prod_{i\in T}x_i y_i z_i\right)\\
 &\qquad=
 (-1)^{|P|+|Q|+|R|}2^{|T|}
 \left(\prod_{i\in P\cup R\cup T}x_i\right)
 \left(\prod_{i\in P\cup Q\cup T}y_i\right)
 \left(\prod_{i\in Q\cup R\cup T}z_i\right).
\end{align*}
The equality follows by collecting all indicators belonging to each variable family. The set $S$ contributes only ones, and is determined by the complement of $P\cup Q\cup R\cup T$.

Substitute the actual Boolean membership indicators for the fixed input sets. For instance, $\prod_{i\in P\cup R\cup T}x_i$ is one precisely when every element of $P\cup R\cup T$ belongs to $A$. Thus
\begin{equation}\label{eq:indicator-expansion}
\begin{aligned}
 I(A,B,C)={}&\sum_{\substack{P,Q,R,T\subseteq[n]\\\text{pairwise disjoint}}}
 (-1)^{|P|+|Q|+|R|}2^{|T|}\\
 &\cdot\ind{P\cup R\cup T\subseteq A}\,
 \ind{P\cup Q\cup T\subseteq B}\,
 \ind{Q\cup R\cup T\subseteq C}.
\end{aligned}
\end{equation}
Notice that the summation domain on the right is independent of $A,B,C$. The indicators control whether a selection contributes for those specific input sets. For example, selecting $-x_i y_i$ is permitted even if $x_i=0$ or $y_i=0$; the selected term simply evaluates to zero.

These sets record choices of collision terms, rather than the actual intersections of the input sets. For example $P$ may contain an element of all three input sets. The remaining choices, with their signs and common-membership correction, produce the necessary cancellation.

\subsection{Summing the weights and the upper zeta transform}
We can express the target functional as a sum over all input triples by multiplying by the disjointness indicator:
\[
 \Delta(a,b,c)=\sum_{A,B,C\subseteq[n]}a(A)b(B)c(C)I(A,B,C).
\]
Insert~\eqref{eq:indicator-expansion}. All sums are finite, so we can interchange the sum over input triples and the sum over the witnesses. For each fixed witness tuple the containment conditions depend separately on $A,B,C$. Hence the three input-set sums factor:
\begin{align*}
 \Delta(a,b,c)={}&\sum_{\substack{P,Q,R,T\subseteq[n]\\\text{pairwise disjoint}}}
 (-1)^{|P|+|Q|+|R|}2^{|T|}\\
 &\cdot\left(\sum_{A\supseteq P\cup R\cup T}a(A)\right)
 \left(\sum_{B\supseteq P\cup Q\cup T}b(B)\right)
 \left(\sum_{C\supseteq Q\cup R\cup T}c(C)\right).
\end{align*}
\begin{definition}[Upper zeta transform]
For a weight function $a$, define
\begin{equation}\label{eq:zeta}
 H_a(U)=\sum_{A\supseteq U}a(A).
\end{equation}
In words, $H_a(U)$ is the total weight of the sets containing $U$. Define $H_b$ and $H_c$ in the same manner. If $|U|>\ell$, then every superset of $U$ has size greater than $\ell$, and all such weights are zero. Therefore $H_a(U)=0$ when $|U|>\ell$.
\end{definition}
For example, if $a$ is supported on 2-sets and $a(\{1,2\})=3$, $a(\{1,3\})=5$, with all other weights zero, then $H_a(\{1\})=8$, $H_a(\{1,2\})=3$, $H_a(\{2,3\})=0$ and $H_a(\varnothing)=8$.

We have proved the following identity.
\begin{lemma}[Collision-witness expansion]\label{lem:collision}
Over every field,
\begin{align}
\Delta(a,b,c)={}&\sum_{\substack{P,Q,R,T\subseteq[n]\\\text{pairwise disjoint}}}
 (-1)^{|P|+|Q|+|R|}2^{|T|}\notag\\
 &\quad\cdot H_a(P\cup R\cup T)H_b(P\cup Q\cup T)H_c(Q\cup R\cup T).\label{eq:witness}
\end{align}
\end{lemma}
This identity is the central algebraic step. The original sets $A,B,C$ have been summed out. All subsequent computations use only the three transform tables and the four witness sets.

\subsection{Precomputation and feasible size tuples}
Compute the three transforms once, before choosing any witness sets. For $H_a$, create one entry for every subset $U$ of size at most $\ell$, initially zero. For each input set $A$ of size at most $\ell$, enumerate its $2^{|A|}$ subsets, and for each $U\subseteq A$ add $a(A)$ to the entry corresponding to $U$. This adds precisely the terms defining $H_a(U)$. The same process applies to $H_b,H_c$.

The number of entries per table is $\sum_{j=0}^{\ell}\binom nj\le (\ell+1)n^\ell$, and the number of additions needed for each is at most
\[
 \sum_{j=0}^{\ell}\binom nj 2^j\le (\ell+1)2^\ell n^\ell=2^{O(\ell)}n^\ell.
\]
For $\ell=0$, the original sum is $a(\varnothing)b(\varnothing)c(\varnothing)$, so suppose $\ell\ge1$.

In~\eqref{eq:witness}, set $p=|P|$, $q=|Q|$, $r=|R|$ and $t=|T|$. In this section $\ell$ is the maximum size of an input set, while $q$ is the size of the specific witness $Q$. All four witnesses are pairwise disjoint. Consequently a term can contribute only if
\begin{equation}\label{eq:constraints}
 p+r+t\le\ell,\qquad p+q+t\le\ell,\qquad q+r+t\le\ell.
\end{equation}
For example, the first condition is necessary for $H_a(P\cup R\cup T)$ to be potentially nonzero. Define the finite set of feasible size tuples
\[
 \mathcal K_\ell=\{(p,q,r,t)\in\mathbb Z_{\ge0}^4:
 p+r+t\le\ell,\ p+q+t\le\ell,\ q+r+t\le\ell\}.
\]
There are at most $(\ell+1)^4$ tuples. With size classes explicitly separated, the expansion becomes
\begin{equation}\label{eq:sizeclasses}
\begin{aligned}
\Delta(a,b,c)={}&\sum_{(p,q,r,t)\in\mathcal K_\ell}
 (-1)^{p+q+r}2^t\\
 &\cdot\sum_{\substack{|P|=p,\ |Q|=q,\ |R|=r,\ |T|=t\\P,Q,R,T\text{ pairwise disjoint}}}
 H_a(P\cup R\cup T)H_b(P\cup Q\cup T)H_c(Q\cup R\cup T).
\end{aligned}
\end{equation}
The inner sum will be evaluated separately for each $T$.

\paragraph{An intermediate running time.}
Even direct enumeration of the witnesses after precomputation yields a meet-in-the-middle algorithm. Adding the three inequalities in~\eqref{eq:constraints} gives
\[
 2(p+q+r)+3t\le3\ell,
 \qquad p+q+r+t\le\frac{3\ell-t}{2}\le\frac{3\ell}{2}.
\]
For a feasible tuple with total size $m=p+q+r+t\le n$, the number of ordered disjoint witness quadruples is
\[
 \binom np\binom{n-p}q\binom{n-p-q}r\binom{n-p-q-r}t
 =\frac{n!}{p!q!r!t!(n-m)!}\le n^m.
\]
Tuples with $m>n$ contribute zero. Evaluation of~\eqref{eq:sizeclasses} using table lookups therefore takes $2^{O(\ell)}n^{\lfloor3\ell/2\rfloor}$ field operations including precomputation. The next step shares computation among witnesses, improving the leading coefficient of $\ell$ in this exponent whenever $\omega+\eta<3$. For very small odd $\ell$ the rounding terms matter (and $\ell=1$ already has a linear-time algorithm).

\subsection{A trace formulation for a fixed common witness and size tuple}
Fix $(p,q,r,t)\in\mathcal K_\ell$ and a particular $t$-set $T$. Let
\[
\begin{aligned}
 F_{p,q,r,t}(T)=
 \sum_{\substack{P,Q,R\subseteq[n]\setminus T\\
 |P|=p,\ |Q|=q,\ |R|=r\\P,Q,R\text{ pairwise disjoint}}}
 H_a(P\cup R\cup T)H_b(P\cup Q\cup T)H_c(Q\cup R\cup T).
\end{aligned}
\]
Then~\eqref{eq:sizeclasses} is
\begin{equation}\label{eq:Tsum}
 \Delta(a,b,c)=\sum_{(p,q,r,t)\in\mathcal K_\ell}(-1)^{p+q+r}2^t
 \sum_{T\in\binom{[n]}t}F_{p,q,r,t}(T).
\end{equation}

Enumerate the $p$-, $q$-, and $r$-subsets of $[n]\setminus T$ in fixed orders, respectively as
\[
 P_1,\ldots,P_{N_P},\quad Q_1,\ldots,Q_{N_Q},\quad
 R_1,\ldots,R_{N_R},
\]
where $N_P=\binom{n-t}{p}$, $N_Q=\binom{n-t}{q}$, and $N_R=\binom{n-t}{r}$. If an index family is empty the contribution is zero. Define three matrices $X_{p,q,r,t}(T)$, $Y_{p,q,r,t}(T)$ and $Z_{p,q,r,t}(T)$. For this fixed choice abbreviate them as $X,Y,Z$ and specify their entries as
\begin{align*}
 X_{ki}&= H_a(P_i\cup R_k\cup T)\ind{P_i\cap R_k=\varnothing},
 &X&\in\F^{N_R\times N_P},\\
 Y_{ij}&= H_b(P_i\cup Q_j\cup T)\ind{P_i\cap Q_j=\varnothing},
 &Y&\in\F^{N_P\times N_Q},\\
 Z_{jk}&= H_c(Q_j\cup R_k\cup T)\ind{Q_j\cap R_k=\varnothing},
 &Z&\in\F^{N_Q\times N_R}.
\end{align*}

All sets indexing the matrices already avoid $T$. The extra indicator in each entry ensures disjointness between the two particular sets indexing it. Their product ensures the three required pairwise conditions. Each term of $F_{p,q,r,t}(T)$ thus corresponds to one product $X_{ki}Y_{ij}Z_{jk}$, while products indexed by intersecting witnesses vanish. We obtain
\begin{equation}\label{eq:trace}
\begin{aligned}
 F_{p,q,r,t}(T)
 &=\sum_{k=1}^{N_R}\sum_{i=1}^{N_P}\sum_{j=1}^{N_Q}X_{ki}Y_{ij}Z_{jk}\\
 &=\sum_{k=1}^{N_R}\sum_{j=1}^{N_Q}(XY)_{kj}Z_{jk}
 =\tr(XYZ).
\end{aligned}
\end{equation}
The indices form a triangle. The edge connecting $P$ and $R$ is weighted by $H_a$, the edge connecting $P$ and $Q$ by $H_b$, and the edge connecting $Q$ and $R$ by $H_c$. The trace sums their products over all triangles, with invalid edges assigned zero. Importantly, computing the trace requires only one matrix multiplication followed by an entrywise scalar contraction. It is unnecessary to form the entire product $XYZ$.

\subsection{Running time}\label{sec:cost}
For a fixed $T$, the matrix construction uses $O(n^{p+r}+n^{p+q}+n^{q+r})$ table accesses and assignments, since each entry requires a lookup and an intersection test on sets of size at most $\ell$. There are at most $n^t$ choices of $T$. By~\eqref{eq:constraints}, the total cost of constructing matrices for a given size tuple is bounded by $O(n^\ell)$, with the polynomial overhead for set operations described in the preliminaries. Thus construction and precomputation will fit within the final exponent.

For the multiplication, we may assume $p\ge q\ge r$. The trace is invariant under cyclic permutations of the factors; transposing all three reverses their order without changing the trace. These operations allow any permutation of the three index dimensions, so we may reorder their roles as needed. For this ordering, $X$ has at most $n^r$ rows and $n^p$ columns, $Y$ at most $n^p$ rows and $n^q$ columns, $Z$ at most $n^q$ rows and $n^r$ columns.

The naive multiplication of $X$ and $Y$ would use $O(n^{p+q+r})$ field operations. Padding with zeros to dimensions $n^r\times n^p$, $n^p\times n^q$, and $n^q\times n^r$ preserves the trace. These bounds also cover $t=n$, since any nonempty index family then consists of the empty subset. One could pad to $(n-t)^p$ and analogously for the other dimensions when $n-t\ge1$; padding to powers of $n$ simplifies the complexity analysis without increasing its exponent.

Divide the $P$-dimension into $n^{p-r}$ blocks and the $Q$-dimension into $n^{q-r}$ blocks, each of length $n^r$. Write $X_i$ for the block of columns of $X$, $Y_{ij}$ for the corresponding block of $Y$ and $Z_j$ for the block of rows of $Z$ (here the indices refer to blocks). Equation~\eqref{eq:trace} becomes
\[
 \tr(XYZ)=
 \sum_{i=1}^{n^{p-r}}\sum_{j=1}^{n^{q-r}}\tr(X_iY_{ij}Z_j).
\]
Every block is square, of side length $n^r$. Compute $X_iY_{ij}$ using Lemma~\ref{lem:mm} in $O(n^{(\omega+\eta)r})$ operations, and contract its entries with $Z_j$ in $O(n^{2r})$ operations. Since $\omega\ge2$, the contraction is covered by the multiplication cost. The case $r=0$ corresponds to scalar blocks of side length one. The total cost for a fixed $T$ is
\[
 O\left(n^{p-r}n^{q-r}n^{(\omega+\eta)r}\right)
 =O\left(n^{p+q+(\omega-2+\eta)r}\right).
\]
Across all $T$ of size $t$, the exponent becomes $t+p+q+(\omega-2+\eta)r$. From the constraints and the ordering we have $t+p+q\le\ell$ and $2r\le\ell-t$. Therefore
\begin{equation}\label{eq:exponent}
 t+p+q+(\omega-2+\eta)r
 \le \ell+(\omega-2+\eta)\lfloor\ell/2\rfloor.
\end{equation}
Summing over at most $(\ell+1)^4$ feasible tuples, including precomputation and the scalar factors in~\eqref{eq:Tsum}, proves Theorem~\ref{thm:wdt}. For even $\ell=2d$ the exponent is $(\omega+\eta)d$. For odd $\ell=2d+1$ it is $(\omega+\eta)d+1$. This yields the compact expression in~\eqref{eq:wdt-time}. The factor $2^{O(\ell)}$ includes the subset enumeration for the transforms, the polynomial number of tuples, and polynomial factors in $\ell$.

\paragraph{Algorithm summary.}
\begin{enumerate}
\item Compute and store the three upper zeta transforms on subsets of size at most $\ell$.
\item Enumerate $\mathcal K_\ell$. For each tuple enumerate all $t$-sets $T$.
\item Construct the three matrices with subsets of $[n]\setminus T$ as indices. Evaluate the trace by the square-block method.
\item Multiply each trace by $(-1)^{p+q+r}2^t$ and add it to the accumulator. Return the accumulated sum.
\end{enumerate}
In characteristic two, skip every tuple with $t>0$ because its coefficient is zero. The algorithm uses no factorial divisions or field-size-dependent interpolation.

\subsection{Small examples and comparison}
When $\ell=1$, suppose the weight functions are supported on singleton sets. Put $a_i=a(\{i\})$ and $a_*=\sum_i a_i$, defining $b_i,c_i,b_*,c_*$ analogously. Equation~\eqref{eq:witness} specializes to
\begin{align*}
\Delta(a,b,c)={}&a_*b_*c_*-c_*\sum_i a_i b_i-a_*\sum_i b_i c_i\\
 &-b_*\sum_i c_i a_i+2\sum_i a_i b_i c_i.
\end{align*}
All witness tuples other than the empty tuple, a single pairwise witness, or a single common witness are infeasible. The formula uses linear time in $n$ as predicted. When $\ell=2$, the class $p=q=r=1,t=0$ produces matrices with singletons as indices, zero diagonal and two-set weights off the diagonal. It is an ordinary weighted triangle contraction. All other classes fit within its exponent $\omega+\eta$.

For general even $\ell$, the class $p=q=r=\ell/2,t=0$ gives square matrices of side roughly $n^{\ell/2}$ for fixed $\ell$. The proof bounds all other classes by the same leading exponent. The odd case permits a common witness of size one together with $p=q=r=\lfloor\ell/2\rfloor$.

\begin{center}
\begin{tabularx}{\textwidth}{@{}lX@{}}
\toprule
Method & Arithmetic-operation bound (set-operation overhead suppressed)\\
\midrule
Direct input triples & $2^{O(\ell)}n^{3\ell}$\\
Witness enumeration (this work) & $2^{O(\ell)}n^{\lfloor3\ell/2\rfloor}$\\
BKK~\cite{BKK}, general bound & $n^{1.364112\ell+O(1)}$ with their numerical estimates\\
This work, matrix multiplication & $2^{O(\ell)}n^{(\omega+\eta)\lfloor\ell/2\rfloor+(\ell\bmod2)}$\\
\bottomrule
\end{tabularx}
\end{center}
BKK~\cite{BKK} analyze fixed $\ell$ and bounded-bit integer weights. The running time depends on both the square matrix multiplication exponent $\omega$ and the dual rectangular exponent $\alpha$ (the largest asymptotic inner-dimension exponent allowing quadratic rectangular multiplication). In particular their general theorem~\cite{BKK} gives leading exponent $4\ell/3$ when $\alpha\ge1/2$. The recent estimates in~\cite{AvdBZ} give $\alpha\ge1/2$ and $\omega\le9/4$, so even substituting these into the BKK general guarantee~\cite{BKK}, our leading exponent $9\ell/8$ up to slack is smaller. The comparison is with the published bounds, and does not exclude further improvements to BKK's method~\cite{BKK}. The new proof also gives the field-valued, uniform parameter bound and a direct explanation of the special cases.

\section{Exact rank exponents for disjoint triples}\label{sec:rank}
We now interpret the weighted sum as a polynomial in independent input weights, and treat the subset sizes as fixed constants while $n$ grows. Fix three nonnegative integers $a,b,c$ (in this section these denote cardinalities). Define
\[
 D_{n;a,b,c}=\sum_{\substack{A\in\binom{[n]}a,\ B\in\binom{[n]}b,\ C\in\binom{[n]}c\\
 A\cap B=A\cap C=B\cap C=\varnothing}} X_A Y_B Z_C.
\]
The three variable families are independent; we write $D_{n,\ell}=D_{n;\ell,\ell,\ell}$. The coefficient tensor has an entry one for disjoint triples and zero otherwise.

\subsection{Rank, restrictions, and asymptotic rank}
Recall that tensor rank is the minimum number of products of three linear forms needed to express the trilinear polynomial. A \emph{linear restriction} of a tensor substitutes linear forms separately for its three input families. This operation cannot increase rank: applying the substitutions to a rank decomposition gives a decomposition of the restricted form of at most the same length. An invertible linear change of basis preserves rank because it is a restriction in both directions.

If $M$ and $N$ are tensors, their tensor product $M\otimes N$ has its respective variable families indexed by pairs of original indices and its coefficients are products of the corresponding coefficients. A product of rank decompositions gives $\rank(M\otimes N)\le\rank(M)\rank(N)$. Hence for nonzero $M$ the limit
\[
 \widetilde R_\F(M)=\lim_{j\to\infty}\rank_\F(M^{\otimes j})^{1/j}
 =\inf_{j\ge1}\rank_\F(M^{\otimes j})^{1/j}
\]
exists by submultiplicativity, and is called its asymptotic rank. For the zero tensor it is zero. Asymptotic rank is also monotone under restrictions, and no larger than ordinary rank. The direct sum $M\oplus N$ is the sum of the two forms on disjoint variable families in each of the three modes. We will use a consequence of Strassen's spectral characterization~\cite{StrassenSpectrum,Spectrum} for direct sums of identical tensors; it is explicitly stated in the lower-bound proof.

For nonnegative integer exponents $u,v,w$, write $\omega_\F(u,v,w)$ for the rank exponent of the rectangular matrix multiplication tensor $\langle N^u,N^v,N^w\rangle$, whose trilinear form is $\sum_{i,j,k}x_{ij}y_{jk}z_{ki}$, with $i\in[N^u]$, $j\in[N^v]$, and $k\in[N^w]$. The exponent is invariant under permutations of its arguments. For any integer $B\ge2$,
\begin{equation}\label{eq:asymrect}
\widetilde R_\F(\langle B^u,B^v,B^w\rangle)=B^{\omega_\F(u,v,w)}.
\end{equation}
Indeed, the $j$th tensor power has dimensions $(B^j)^u,(B^j)^v,(B^j)^w$. Padding intermediate sizes gives the same limiting exponent along powers of $B$ as along all positive integers. Tensoring fixed base algorithms proves the matching upper bound with arbitrarily small exponent slack. The usual square exponent is $\omega=\omega_\F(1,1,1)$.

\subsection{Characterization via rectangular multiplication}
Let $\mathcal P_\F(a,b,c)$ consist of nonnegative integer quadruples $(u,v,w,t)$ satisfying
\[
 u+w+t\le a,\quad u+v+t\le b,\quad v+w+t\le c,
\]
with the additional constraint $t=0$ if $\operatorname{char}\F=2$. Define
\[
 \gamma_\F(a,b,c)=\max_{(u,v,w,t)\in\mathcal P_\F(a,b,c)}\bigl(t+\omega_\F(u,v,w)\bigr).
\]
\begin{theorem}[Exact rank exponent]\label{thm:rank}
For any fixed field and any fixed nonnegative $a,b,c$, as $n\to\infty$,
\[
 R_\F(D_{n;a,b,c})=n^{\gamma_\F(a,b,c)+o(1)},\qquad
 \widetilde R_\F(D_{n;a,b,c})=n^{\gamma_\F(a,b,c)+o(1)}.
\]
\end{theorem}
\paragraph{Proof idea.}
The upper bound adds the costs of a fixed number of size classes. For the lower bound we must isolate a class of maximum exponent without interference from the others. The change of variables is crucial. For instance, with sizes $(2,2,2)$ take three disjoint blocks and retain only transformed variables indexed by pairs crossing the first and third, first and second, and second and third blocks, respectively. If the first two pairs choose different elements in the first block, each appears just once. The expansion contains no such term. Consequently the choices match, giving the shared index of a matrix product. The general proof replaces each choice by a tuple of choices. A fourth block supplies an index common to all three families, producing independent copies of the same product.

\begin{proof}
\textit{Upper bound.} Apply~\eqref{eq:witness} with the corresponding three upper bounds on the transform argument sizes. Each fixed $T$ contributes a rectangular trace tensor as in~\eqref{eq:trace}, with index dimensions at most $n^u,n^v,n^w$. Its rank is at most $n^{\omega_\F(u,v,w)+o(1)}$ by linear restriction (the masks and linear forms may lower the rank); there are at most $n^t$ choices of $T$. In characteristic two nonempty common witnesses have zero coefficient. Summing the finitely many feasible cases bounds ordinary rank and hence asymptotic rank by $n^{\gamma+o(1)}$.

\medskip\noindent\textit{Lower bound.} First consider the at-most-size tensor on a ground set of $N$ elements. Its three upper zeta transforms $H_X,H_Y,H_Z$ are invertible linear changes of variables, since the subset-inclusion matrices are triangular with diagonal entries $1$. Explicitly, $X_A=\sum_{S\supseteq A,\ |S|\le a}(-1)^{|S\setminus A|}H_X(S)$, and analogously for the other families. Hence the transformed quantities can be treated as independent indeterminates. This is valid even in characteristic two.

Fix a feasible $(u,v,w,t)$. Choose $B\ge2$ proportional to $N$ with $(u+v+w+t)B\le N$ (if the sum is zero the lower bound is the scalar tensor). Partition these elements into four disjoint blocks $U,V,W,L$, each subdivided into $u,v,w,t$ groups respectively of $B$ elements. A transversal takes one element from each group, including the unique empty transversal for zero groups. Keep only $H_X$ indexed by unions of a $U$-, $W$- and $L$-transversal, $H_Y$ indexed by unions of a $U$-, $V$- and $L$-transversal, and $H_Z$ indexed by unions of a $V$-, $W$- and $L$-transversal. Set the other transformed variables to zero.

To see why this produces matrix multiplication, label the surviving transformed variables by $\widehat X_{i,k,l}$, $\widehat Y_{i,j,l}$ and $\widehat Z_{j,k,l}$, with $i,j,k,l$ the transversal labels in $U,V,W,L$. Every element in a surviving monomial of~\eqref{eq:witness} occurs in two or three of its three support sets. In a $U$-group the first two families must select the same element, because an unmatched selection would appear only once; the same reasoning holds for $V,W$. In an $L$-group all three selections must agree: if not, at least one selection is unique. Thus the allowed monomials are exactly those in which all shared transversal indices agree. For any such monomial the witness sets are unique, recovered as the pair-only and triple intersections. Its coefficient is $(-1)^{u+v+w}2^t$, nonzero by feasibility and the characteristic condition. After rescaling one family, the restricted polynomial is
\[
 \sum_{l=1}^{B^t}\sum_{i=1}^{B^u}\sum_{j=1}^{B^v}\sum_{k=1}^{B^w}
 \widehat X_{i,k,l}\widehat Y_{i,j,l}\widehat Z_{j,k,l}.
\] For each fixed $l$ the sum over $i,j,k$ is one matrix multiplication tensor, and different $l$ use disjoint variable families. We obtain the linear restriction
\begin{equation}\label{eq:direct-sum}
 \bigoplus_{i=1}^{B^t}\langle B^w,B^u,B^v\rangle.
\end{equation}
Notice that the independent variables are in the \emph{zeta basis}; restricting original weight variables in the same way would not force equality of the transversal indices.

To lower-bound~\eqref{eq:direct-sum}, we use Strassen's asymptotic spectrum theorem~\cite{StrassenSpectrum,Spectrum}. This states that asymptotic rank is the maximum of a family of functions $\phi$ on tensors with the following properties: $\phi$ is monotone under restrictions, additive under direct sum, multiplicative under tensor product, and takes value $d$ on the diagonal tensor $\sum_{i=1}^d x_i y_i z_i$. These functions are called spectral points. The maximum formula applies to exact asymptotic rank over the ground field; see also the field-explicit formulation in~\cite[Theorem 4.2]{AvdBZ}. For $d$ copies of the same tensor $M$,
\[
 \widetilde R_\F(\underbrace{M\oplus\cdots\oplus M}_{d})
 =\max_\phi d\phi(M)=d\widetilde R_\F(M).
\]
This is not an assumption of additivity of ordinary rank, or of asymptotic rank for arbitrary nonidentical tensors. Applying this identity and~\eqref{eq:asymrect} shows that the restriction has asymptotic rank $B^{t+\omega_\F(u,v,w)}$.

Finally, the at-most-size tensor on $N=n-a-b-c$ elements is a restriction of $D_{n;a,b,c}$: reserve disjoint private dummy blocks of sizes $a,b,c$ for the respective families and pad each set to the prescribed size with a fixed initial segment of its own dummy block. Each padding map is injective and disjointness between families is unchanged. Set all other exact-size variables to zero. Since $a,b,c$ are fixed and $B=\Theta(n)$, with constants allowed to depend on these sizes and $\F$, the lower bound is $\Omega(n^{t+\omega_\F(u,v,w)})$ for each feasible tuple, and maximizing completes the proof for both ranks. In particular, the lower bound is an ordinary $\Omega(n^\gamma)$ bound for fixed sizes, not merely an exponent lower bound with slack.
\end{proof}

\begin{corollary}[Equal sizes, all characteristics]\label{cor:equal}
For fixed $q=2p$ the exponent is $p\omega$ in every field. For fixed $q=2p+1$ it is $1+p\omega$ if $\operatorname{char}\F\ne2$, and $\omega_\F(p+1,p,p)$ if $\operatorname{char}\F=2$.
\end{corollary}
\begin{proof}
The square-block construction also bounds rank: a rank decomposition of each block matrix multiplication, contracted with the third block, is a sum of equally many products of three linear forms. Summing these decompositions over the blocks and witnesses as in~\eqref{eq:exponent} gives an exponent at most $q+(\omega-2)\lfloor q/2\rfloor$. For even $q$ choose $(u,v,w,t)=(p,p,p,0)$ in Theorem~\ref{thm:rank}; for odd $q$ and characteristic not two choose $(p,p,p,1)$. These achieve the bound. In characteristic two take $t=0$. By symmetry assume $u\ge v\ge w$. Then $u+v\le 2p+1=q$, $v\le p$, and $(u,v,w)$ is coordinatewise at most $(q-v,v,v)$. For $p>0$ the latter lies on the line segment between $(q,0,0)$ and $(p+1,p,p)$. The rectangular exponent is coordinatewise monotone by zero padding. For the rational convex-combination inequality, tensor the multiplication tensors with base dimensions $N^{p-v}$ and $N^v$ for the two endpoint triples. The resulting dimensions are those for $p$ times the convex-combination triple at base $N$, and submultiplicativity of rank gives the weighted sum of their exponent bounds after dividing by $p$. Thus the rectangular exponent is convex at the required rational fraction $v/p$. Hence the exponent is at most the larger of $\omega_\F(q,0,0)=q$ and $\omega_\F(p+1,p,p)\ge q$ (the latter follows from the largest flattening dimension). The second endpoint is feasible. If $p=0$, every feasible tuple has at most one nonzero coordinate and the maximum is $1$.
\end{proof}
\paragraph{Conditional numerical consequences.}
The all-field upper bound $\omega\le9/4$ of~\cite{AvdBZ} and the lower bound $\omega\ge9/4$ reported in the November 2026 preprint~\cite{OAI94} together imply $\omega=9/4$ if both external results hold. Under these bounds, for fixed even $\ell$ the rank exponent is $9\ell/8$, and for fixed odd $\ell$ outside characteristic two it is $9(\ell-1)/8+1$. Our symbolic characterization does not depend on establishing either numerical result. In particular, the lower bound for even $\ell$ is $n^{\omega\ell/2-o(1)}$ with the corresponding matrix multiplication exponent of the ground field.

\paragraph{Example: triples of three-element sets.}
In characteristic two, the exponent in Corollary~\ref{cor:equal} is
$\omega_\F(2,1,1)$. The rectangular matrix multiplication bound of
Amanov, van den Berg and Zuiddam~\cite[Theorem 1.2]{AvdBZ} gives
$\omega_\F(2,1,1)\le 25/8$. In other characteristics, the corollary
gives $1+\omega_\F$, which equals $13/4$ if one uses the matching
square lower bound reported in the November 2026 preprint~\cite{OAI94}.
Thus, assuming that lower bound, the rank exponent is strictly smaller
in characteristic two: $25/8<13/4$. This comparison concerns the
tensor with explicit weights and does not give a lower bound for
circuit-input multilinear coefficient summation.

\paragraph{Fixed-size arithmetic evaluation.} For fixed $a,b,c$, the same contraction using rectangular multiplication evaluates the tensor in $n^{\max\{a,b,c,\gamma_\F(a,b,c)\}+o(1)}$ field operations: the extra maximum accounts for reading the original weights and computing zeta tables. A fixed rectangular base rank decomposition can be recursively implemented with linear-processing cost controlled by the largest of its three flattening dimensions, which is at most the rank of the base tensor, just as in Lemma~\ref{lem:mm}. Padding to powers of its fixed base $B$ and allowing arbitrarily small slack gives the stated arithmetic exponent. The number of tuples is fixed and the matrix entry counts are bounded by $n^{\max(a,b,c)}$ across all common witnesses. For equal $q$ the maximum is $\gamma\ge q$. This is a fixed-size exponent statement; the uniform-in-$q$ algorithm in Theorem~\ref{thm:wdt} instead uses square blocks and a single fixed base routine.

\subsection{What the rank characterization settles}
The table distinguishes two questions. The middle column records the arithmetic exponents of the algorithms in~\cite{BKK}. The last column gives the exponent of both ranks over the chosen field. For the BKK column~\cite{BKK}, $\omega$ has the meaning in their arithmetic model. All exponents are understood up to arbitrarily small slack.
\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Set size & BKK algorithm~\cite{BKK} & Rank exponent here ($\operatorname{char}\F\ne2$)\\
\midrule
$2$ & $\omega$ & $\omega_\F$\\
$3$ & $1+\omega$ & $1+\omega_\F$\\
$4$ & $2\omega$ & $2\omega_\F$\\
General fixed $\ell$ & $4\ell/3+O(1)$ for $\alpha\ge1/2$ &
$\lfloor\ell/2\rfloor\omega_\F+(\ell\bmod 2)$\\
\bottomrule
\end{tabular}
\end{center}
For even sizes the last column holds in all characteristics. In characteristic two the odd case changes because $2^t$ vanishes for $t>0$ in~\eqref{eq:witness}. Thus already for $\ell=3$ the answer involves a rectangular exponent, as explained above.

\paragraph{Why a single set size suffices.}
For $\ell=2p$ take $(u,v,w,t)=(p,p,p,0)$ in the restriction~\eqref{eq:direct-sum}. After padding with private elements, the tensor contains a square matrix multiplication tensor of side $B^p$ for $B=\Theta(n)$. Consequently even an \emph{asymptotic} rank bound $\widetilde R_\F(D_{n,2p})=O(n^\beta)$ implies
\[
 B^{p\omega_\F}\le\widetilde R_\F(D_{n,2p})=O(n^\beta),
 \qquad\text{hence}\qquad \omega_\F\le\beta/p.
\]
BKK~\cite{BKK} recover matrix multiplication through an auxiliary form and estimates involving several subset sizes. They also use private padding. Here the invertible basis change isolates the desired product directly. For odd sizes outside characteristic two, the extra common index yields $B$ independent copies, accounting for the additional unit in the exponent.

\paragraph{Scope of optimality.}
The lower bound concerns decompositions of the explicit trilinear form. It does not by itself lower-bound arbitrary arithmetic circuits computing the scalar sum, or algorithms given a succinct circuit for MLC. The constants in the restriction depend on the fixed sizes. In particular, the proof does not give the corresponding exponent when $\ell$ grows with $n$ as in balanced tripartitioning~\cite{BKKN}.

\section{Multilinear coefficient summation beyond meet-in-the-middle}\label{sec:mlc}
The goal is to improve the leading $k/2$ dependence in the algorithms of Arvind et al.~\cite{ACDM}, Pratt~\cite{Pratt} and Bharadwaj and Raja~\cite{BR}. We use the circuit to construct the three inputs to Theorem~\ref{thm:wdt}. The rank lower bound in Section~\ref{sec:rank} places no optimality constraint on this reduction.
\begin{theorem}[Main algorithm]\label{thm:main}
Let $\F$ be any fixed field, and let $C$ be a size-$s$ division-free arithmetic circuit over $\F$ computing $f\in\F[x_1,\ldots,x_n]$. For $n\ge2$, $1\le k\le n$, and every fixed $0<\varepsilon\le1$, there is a deterministic algorithm computing~\eqref{eq:mlc} in
\begin{equation}\label{eq:main-time}
2^{O(k)}n^{(\omega_{\F}/6+\varepsilon)k}(s+n)^{O(1/\varepsilon)}
\end{equation}
field operations. The field may have arbitrary characteristic and cardinality.
\end{theorem}
\subsection{Homogenization}
Only the homogeneous component $f_k$ of degree $k$ contributes to~\eqref{eq:mlc}. A circuit can have degree exponential in its size, as repeated squaring illustrates. We can nevertheless isolate $f_k$ at a cost polynomial in $s$ and $k$.

\begin{lemma}[Strassen's homogenization lemma~{\cite{Strassen73,SY}}]\label{lem:hom}
Given a division-free circuit of size $s$ computing $f$ over any field, one can construct a homogeneous circuit of size $O(s(k+1)^2)$ computing $f_k$ in $O(s(k+1)^2)$ operations.
\end{lemma}
For the standard construction see Shpilka and Yehudayoff~\cite{SY}. We use $\MLC_k(f)=\MLC_k(f_k)$ throughout. Write $S_0=s+n$. Since $k\le n$, preprocessing polynomial in $s,n,k$ costs $S_0^{O(1)}$. The exceptional cases are immediate. For $k>n$ the answer is zero, and for $k=0$ it is $f(\mathbf0)$. For $n=k=1$ one evaluates the degree-one component at $1$.

\subsection{Homogeneous depth reduction}
We need a circuit in which expanding a product makes predictable progress in degree. We state the form of the balancing theorem that we use, following Chillara, Kumar, Saptharishi and Vinay~\cite{CKSV}.

\medskip\noindent\textbf{Depth-reduction theorem}
(Valiant, Skyum, Berkowitz and Rackoff~\cite{VSBR}, Allender, Jiao, Mahajan and Vinay~\cite{AJMV}, in the form of~\cite[Theorem 2.1]{CKSV}).
\emph{Given a homogeneous circuit of size $s'$ computing an $n$-variate homogeneous polynomial of degree $k\ge1$, one can construct, in time polynomial in $s',n,k$, a homogeneous circuit $C'$ over the same field computing that polynomial, of size $\poly(s',n,k)$ and depth $O(\log(k+1))$. Addition gates may have unbounded fan-in. Each multiplication gate has at most five children, each of degree at most half the degree of the gate.}
\medskip

Scalar coefficients are allowed on edges. We use formal homogeneous degrees, so a gate producing zero through cancellation keeps its assigned degree. We need no polynomial identity test. Write $S\ge2$ for the size of $C'$ (taking the maximum with two). Then $S=S_0^{O(1)}$. Write $f_v$ for the polynomial at gate $v$.

\paragraph{What one expansion gives.}
For a gate $v$ of degree $d\ge2$, follow sums down to the first product gates. Each reached product has degree $d$. Combine paths reaching the same product by summing their scalar weights. Thus
\begin{equation}\label{eq:localproduct}
 f_v=\sum_{\ell=1}^{L_v}\alpha_{v,\ell}
 \prod_{j=1}^{r_{v,\ell}} f_{u_{v,\ell,j}},
 \qquad L_v\le S,\quad r_{v,\ell}\le5.
\end{equation}
Constants are folded into $\alpha_{v,\ell}$. Each displayed product has positive factor degrees summing to $d$, each at most $d/2$. A formal zero input contributes no alternatives. To compute the coefficients without enumerating paths, store at every sum gate the weighted sum of its children's coefficient vectors, indexed by the first product gates. Each such product starts with its own unit vector. A topological traversal takes polynomial time in $S$.

\subsection{Decomposition into products of low-degree polynomials}
\begin{lemma}[Partial homogeneous depth reduction]\label{lem:decomp}
For $1\le h\le k$ the output $f_k$ of $C'$ admits a decomposition
\begin{equation}\label{eq:decomp}
 f_k=\sum_{i=1}^{M}\lambda_i\prod_{j=1}^{m_i} f_{v_{ij}},
 \qquad M\le S^{O(k/h)},\qquad m_i=O(k/h).
\end{equation}
Here $\lambda_i\in\F$, each $v_{ij}$ is a gate of $C'$ of degree between $1$ and $h$, and $\sum_j\deg(v_{ij})=k$ for each $i$. The decomposition can be enumerated in $S^{O(k/h)}$ time.
\end{lemma}

\paragraph{What the decomposition represents.}
Equation~\eqref{eq:decomp} is an identity in $\F[x_1,\ldots,x_n]$. It imposes no additional wiring on $C'$. The number of products can exceed the number of gates. Each individual factor has a gate in $C'$, although a whole summand need not have one. A repeated gate identifier represents a separate factor occurrence each time it appears.

\paragraph{Proof idea.}
Eventually we want three products of degrees close to $k/3$. Smaller factors give us more freedom to form those products. We expand only factors of degree greater than $h$, keeping the others as gate references. Fully expanding the latter into monomials could already require listing $\binom{n+h-1}{h}$ terms for a single factor.

Halving bounds the number of successive splits along a chain of factors. Several factors in the same product can still require expansion. For example, when $k=16$ and $h=4$, a degree pattern may evolve as
\[
 (16)\longrightarrow(8,8)\longrightarrow(4,4,8)
 \longrightarrow(4,4,4,4).
\]
There are two rounds of halving but three individual expansions. Each expansion may introduce $S$ alternatives. We must therefore count all the individual expansions that produced a given term. We adapt the argument in the proof of~\cite[Theorem 2.2]{CKSV}. The quantity we count is the number of factors of degree greater than $h/8$. This count increases at each step, while homogeneity bounds it from above.

\begin{proof}
If $h=k$, retain the output gate alone. Otherwise start with the single factor $f_k$. Whenever a term contains a factor of degree greater than $h$, choose the first such occurrence in its list. For convenience write that term as $\lambda g_1\cdots g_m$, with the chosen factor first. Applying~\eqref{eq:localproduct} to $g_1$ and distributing gives
\[
 \lambda g_1g_2\cdots g_m
 =\sum_{\ell=1}^{L}\lambda\alpha_\ell
 \left(\prod_{j=1}^{r_\ell}p_{\ell j}\right)g_2\cdots g_m.
\]
We call this replacement an \emph{individual expansion}. The algorithm keeps every resulting term. To analyse a single derivation, follow any one of those terms at each step. The sum of the factor degrees remains $k$.

\medskip\noindent\textbf{Claim.}
\emph{After $r$ individual expansions along any such derivation, the current term contains at least $r+1$ factor occurrences of degree strictly greater than $h/8$.}

\smallskip\noindent\emph{Proof of the claim.}
Initially $r=0$ and $k>h$, so the output itself supplies one occurrence. Assume the assertion holds after $r$ expansions and consider any further expansion. Write $d=\deg(g_1)>h$. For an arbitrary resulting term, arrange the new degrees in decreasing order $d_1\ge\cdots\ge d_5$, appending zeros only for this calculation. The largest accounts for at most half the degree. Thus
\[
 4d_2\ge d_2+d_3+d_4+d_5=d-d_1\ge d/2,
 \qquad d_1\ge d_2\ge d/8>h/8.
\]
By induction at least $r+1$ occurrences exceeded $h/8$ before the expansion. Removing $g_1$ leaves at least $r$ of them. The two largest new factors bring the count to at least $r+2$, proving the claim.\hfill$\diamond$

\paragraph{Counting summands.}
The threshold for expanding a factor is $h$. The smaller threshold $h/8$ appears only in the proof. If $e_1,\ldots,e_{r+1}$ are degrees of occurrences guaranteed by the claim, then
\[
 k\ge\sum_{j=1}^{r+1}e_j>(r+1)\frac h8.
\]
Hence $r<8k/h-1$. In the expansion tree the root represents $f_k$, each node represents an entire term, and its children represent the alternatives from expanding one occurrence. Each node has at most $S$ children. Every path has length $O(k/h)$, so the tree has at most $S^{O(k/h)}$ nodes. The output terms are the leaves that have no factor of degree greater than $h$. An empty sum contributes no row.

\paragraph{Counting factors.}
Each expansion replaces one occurrence with at most five. A term reached after $r$ expansions thus has at most $1+4r=O(k/h)$ occurrences. This proves the structural bounds. We detail the enumeration cost immediately below.
\end{proof}
\subsubsection{Constructing the table of summands}
Represent a term by $(\lambda,v_1,\ldots,v_m)$, meaning $\lambda\prod_j f_{v_j}$. Its coefficient is known even though we have yet to compute the monomial coefficients within its factors. Table~\ref{tab:terms} shows the output. Degrees may be looked up by identifier.
\begin{table}[ht]
\centering
\begin{tabular}{cll}
\toprule
Coefficient & Gate identifiers & Formal degrees $d_{ij}=\deg(v_{ij})$\\
\midrule
$\lambda_1$ & $v_{11},\ldots,v_{1m_1}$ & $d_{11},\ldots,d_{1m_1}$\\
$\lambda_2$ & $v_{21},\ldots,v_{2m_2}$ & $d_{21},\ldots,d_{2m_2}$\\
$\vdots$ & $\vdots$ & $\vdots$\\
$\lambda_M$ & $v_{M1},\ldots,v_{Mm_M}$ & $d_{M1},\ldots,d_{Mm_M}$\\
\bottomrule
\end{tabular}
\caption{The table $\mathcal T$ after expansion. Each row has total degree $k$.}\label{tab:terms}
\end{table}

Initialize a stack with $(1,v_{\rm out})$. Pop a tuple. If all degrees are at most $h$, append the tuple to $\mathcal T$. Otherwise, writing the chosen occurrence first as in the proof, use~\eqref{eq:localproduct} to push the tuples
\[
 (\lambda\alpha_{v_1,\ell},u_{v_1,\ell,1},\ldots,
 u_{v_1,\ell,r_{v_1,\ell}},v_2,\ldots,v_m)
 \qquad(1\le\ell\le L_{v_1}).
\]
Distributivity preserves the sum represented by the stack and completed rows. When the stack empties, the table represents $f_k$.

\paragraph{Space and construction time.}
There are $S^{O(k/h)}$ rows, each with one field element and $O(k/h)$ identifiers. After the preprocessing of Section~5.2, a scan takes $O(k/h)$ operations. Multiplying coefficients and copying the retained identifiers for at most $S$ children takes $O(Sk/h)$ operations per node. With one word per identifier or degree and unit-cost field arithmetic, the time is
\[
 \poly(S)+S^{O(k/h)}\cdot O(Sk/h)=S^{O(k/h)}.
\]
The same bound holds for space. Here $S\ge2$ and $k/h\ge1$ suffice. No comparison between $S$ and $k$ is needed.

\subsection{Grouping the factors into three products}
Why not stop as soon as every degree is at most $k/3$? Take $k=12$ and four factors of degree three. Each degree is strictly below four, yet some group must take two factors. Even the best grouping,
\[
 \underbrace{(g_1g_2)}_{6}\ \underbrace{(g_3)}_{3}\ \underbrace{(g_4)}_{3},
\]
has maximum degree $k/2$. Using that maximum alone in the weighted-triples bound would give a leading exponent $\omega k/4$, which cannot certify an improvement over $k/2$. We therefore choose smaller factors and quantify the imbalance they allow.

\begin{lemma}[Balanced grouping of homogeneous factors]\label{lem:group}
Let $g_1,\ldots,g_m$ have homogeneous degrees $d_j\le h$ with $\sum_j d_j=k$. For $U\subseteq[m]$ put $D(U)=\sum_{j\in U}d_j$. One can partition the indices into three possibly empty sets $P,Q,R$ with
\begin{equation}\label{eq:balance}
 \max\{D(P),D(Q),D(R)\}\le k/3+2h/3.
\end{equation}
Given the degrees, the partition takes $O(m)$ word operations.
\end{lemma}

\paragraph{Proof idea.}
Think of the degrees as weights of indivisible objects. Put each object in a bin of smallest current weight. Look back at the last object added to the bin that ends up heaviest. Just before this insertion the bin held at most a third of the weight already distributed. Only the last insertion can raise its weight above the target average.

\begin{proof}
Use the following greedy algorithm.
\begin{enumerate}
\item Initialize $P,Q,R$ to the empty set and their totals to zero.
\item For $j=1,\ldots,m$, choose a group of minimum current total, breaking ties arbitrarily. Insert $j$ and increase that total by $d_j$.
\item Return the three groups.
\end{enumerate}
Each index is assigned once. If $k=0$ the bound is immediate. Otherwise take $P$ to be a group of largest final degree and let $d$ be the degree of the last factor assigned to $P$. Immediately before this assignment write the three totals as $p,b,c$, respectively. The algorithm chose $P$, so $p\le b$ and $p\le c$. Since the factor of degree $d$ is still unassigned, and others might also be waiting,
\[
 3p\le p+b+c\le k-d.
\]
No later assignment changes $P$. Hence
\[
 D(P)=p+d\le\frac{k-d}{3}+d
 =\frac{k}{3}+\frac{2d}{3}\le\frac{k}{3}+\frac{2h}{3}.
\]
This bounds all three totals. Maintaining them takes constant work per factor.
\end{proof}

\paragraph{Remark on tightness.}
For four factors of degree $h$, we have $k=4h$. Every grouping has maximum degree at least $2h$, exactly $k/3+2h/3$. Thus even an optimal grouping cannot improve the coefficient $2/3$ uniformly when factors must remain intact.

\subsubsection{Applying the grouping procedure to the table of summands}
Apply Lemma~\ref{lem:group} independently to each row of $\mathcal T$. For its partition $P_i,Q_i,R_i$ set
\[
 A_i=\prod_{j\in P_i} f_{v_{ij}},\qquad
 B_i=\prod_{j\in Q_i} f_{v_{ij}},\qquad
 C_i=\prod_{j\in R_i} f_{v_{ij}}.
\]
An empty product is $1$. Each occurrence is used exactly once, so
\begin{equation}\label{eq:three}
 f_k=\sum_{i=1}^M\lambda_i A_i B_i C_i,\qquad
 \max\{\deg A_i,\deg B_i,\deg C_i\}\le q:=
 \left\lfloor\frac{k+2h}{3}\right\rfloor .
\end{equation}
The degrees add to $k$ in each row. A grouped product need not be available at any individual gate of $C'$. Its list specifies which outputs to multiply.

\begin{table}[ht]
\centering
\begin{tabular}{cccc}
\toprule
Coefficient & Factors of $A_i$ & Factors of $B_i$ & Factors of $C_i$\\
\midrule
$\lambda_1$ & $(v_{1j})_{j\in P_1}$ & $(v_{1j})_{j\in Q_1}$ & $(v_{1j})_{j\in R_1}$\\
$\lambda_2$ & $(v_{2j})_{j\in P_2}$ & $(v_{2j})_{j\in Q_2}$ & $(v_{2j})_{j\in R_2}$\\
$\vdots$ & $\vdots$ & $\vdots$ & $\vdots$\\
$\lambda_M$ & $(v_{Mj})_{j\in P_M}$ & $(v_{Mj})_{j\in Q_M}$ & $(v_{Mj})_{j\in R_M}$\\
\bottomrule
\end{tabular}
\caption{The grouped table $\mathcal T'$. The last three columns store lists of gate identifiers.}\label{tab:groups}
\end{table}

Table~\ref{tab:groups} has the same number of rows and the same total number of identifiers as Table~\ref{tab:terms}. Since the degrees are available, the grouping costs
\[
 \sum_{i=1}^M O(m_i)\le M\cdot O(k/h)=S^{O(k/h)}.
\]

\subsection{Reduction to weighted disjoint triples}
Fix a row of $\mathcal T'$ and write $d_1,d_2,d_3$ for its three degrees. The groups partition factor occurrences. Their variable sets may overlap. Even within a group,
\[
 (x_1+x_2)(x_2+x_3)=x_1x_2+x_1x_3+x_2^2+x_2x_3
\]
has three squarefree terms despite the shared variable $x_2$. Discarding the entire product would lose all three. Instead, we keep the squarefree coefficients within each group and enforce disjointness across groups.

For sets $U,V,W$ of sizes $d_1,d_2,d_3$, respectively, define
\[
 a_i(U)=[x_U]A_i,\qquad b_i(V)=[x_V]B_i,\qquad c_i(W)=[x_W]C_i .
\]
Extend each function by zero outside its prescribed size. All three tables are supported on sets of size at most $q$.
\begin{lemma}[Disjointness is exactly multilinearity]\label{lem:composition}
For every row of the grouped table,
\begin{equation}\label{eq:compose}
 \MLC_k(A_iB_iC_i)=\Delta(a_i,b_i,c_i).
\end{equation}
\end{lemma}
\begin{proof}
A repeated variable in any selected monomial remains repeated after multiplication. Hence we need only consider the product of the three squarefree parts,
\[
 \sum_{\substack{|U|=d_1,\ |V|=d_2,\ |W|=d_3}}
 a_i(U)b_i(V)c_i(W)x_Ux_Vx_W.
\]
Here $x_Ux_Vx_W$ is squarefree exactly when the sets are pairwise disjoint. Its degree is then $d_1+d_2+d_3=k$. Distinct triples giving the same monomial contribute additively on both sides, including when their coefficients cancel.
\end{proof}
By linearity the desired answer is therefore
\[
 \boxed{\MLC_k(f)=\sum_{i=1}^M\lambda_i\Delta(a_i,b_i,c_i).}
\]
The scalars $\lambda_i$ are already stored in $\mathcal T'$. It remains to compute the three functions in each row.
For example, over any field, take $g=x_1+x_2$, $h=x_2+x_3$, and $\ell=x_1+x_3$. Exactly two choices of one variable from each factor are disjoint, namely $(1,2,3)$ and $(2,3,1)$. Hence $\MLC_3(gh\ell)=2$, which equals zero in characteristic two. The algorithm computes the field-valued sum, not the number of nonzero choices as an integer.

\subsection{Computing coefficient tables by Boolean evaluations}
We now use inclusion--exclusion, as in the coefficient-extraction approach of~\cite{BR}. Pratt's power-sum method~\cite{Pratt,Lee} evaluates the full coefficient sum in its black-box setting. Here we need a separate value for every support within each group. Boolean evaluations give these entries over arbitrary fields.
\begin{lemma}[Squarefree coefficient extraction]\label{lem:coeff}
Let $g$ be homogeneous of degree $d$ and let $A\subseteq[n]$ have size $d$. With $\mathbf1_B\in\F^n$ the vector of ones on $B$ and zeroes elsewhere,
\begin{equation}\label{eq:coeff}
 [x_A]g=\sum_{B\subseteq A}(-1)^{d-|B|}g(\mathbf1_B).
\end{equation}
\end{lemma}
\begin{proof}
By linearity it suffices to consider a monomial $x^\alpha$ of total degree $d$ with support $U=\{i:\alpha_i>0\}$. Its evaluation at $\mathbf1_B$ is $1$ exactly if $U\subseteq B$. If $U\not\subseteq A$, its contribution is zero. Otherwise the sum is
\[
 \sum_{U\subseteq B\subseteq A}(-1)^{|A|-|B|}=(1-1)^{|A\setminus U|},
\]
interpreted as $1$ when $U=A$ and $0$ otherwise. A monomial of degree $d$ whose support is exactly a $d$-set has every exponent equal to one, so the only retained monomial is $x_A$. This integer identity is valid in every field. For $d=0$ the unique coefficient is the constant value of $g$.
\end{proof}
For example, take $g=2x_1^2+3x_1x_2+x_2^2$ and $A=\{1,2\}$. The four evaluations at $(1,1)$, $(1,0)$, $(0,1)$, and $(0,0)$ give $6-2-1+0=3$. The calculation remains valid modulo any prime.

To evaluate a grouped product at $\mathbf1_B$, evaluate $C'$ once in topological order and multiply the values at the gates listed in its column of $\mathcal T'$. This uses $O(S+m_i)$ field operations. For a group of degree $d$, enumerating the $\binom nd$ choices of $A$ and $2^d$ evaluations per choice costs at most $2^d n^d S_0^{O(1)}$. Since $d\le q$ for each group, constructing all three tables for one row costs $2^{O(k)}n^q S_0^{O(1)}$. No division by factorials is required.
\subsection{Proof of the main running time}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
First homogenize by Lemma~\ref{lem:hom}, then use Lemmas~\ref{lem:decomp} and~\ref{lem:group}. For each of the $M\le S_0^{O(k/h)}$ summands, construct the coefficient tables and apply Theorem~\ref{thm:wdt}. By~\eqref{eq:compose}, adding the weighted answers with their coefficients $\lambda_i$ gives the desired result. The cost per summand, including table construction, is at most
\begin{equation}\label{eq:per}
2^{O(k)} n^{(\omega+\eta)q/2}S_0^{O(1)},
\end{equation}
since $\omega\ge2$ and $q\le k$.

Fix $0<\varepsilon\le1$, set $\eta=\varepsilon$, and choose
\[
 h=\max\{1,\lfloor\varepsilon k/4\rfloor\}.
\]
Then $h\le\varepsilon k/4+1$ and $k/h=O(1/\varepsilon)$: if $\varepsilon k/4\ge2$ then the floor is at least $\varepsilon k/8$, and otherwise $k<8/\varepsilon$. Since $q\le k/3+2h/3$, and $\omega+\eta\le4$, we have
\begin{align*}
 \frac{(\omega+\eta)q}{2}
 &\le\frac{(\omega+\varepsilon)k}{6}+\frac{(\omega+\varepsilon)h}{3}\\
 &\le\frac{\omega k}{6}+\frac{\varepsilon k}{6}+\frac{4}{3}\left(\frac{\varepsilon k}{4}+1\right)\\
 &=\left(\frac{\omega}{6}+\frac{\varepsilon}{2}\right)k+\frac{4}{3}\\
 &\le\left(\frac{\omega}{6}+\varepsilon\right)k+2.
\end{align*}
The factor $n^2$ is absorbed into $S_0^{O(1/\varepsilon)}$. Multiplying~\eqref{eq:per} by the number of summands, and adding the construction and accumulation costs, proves~\eqref{eq:main-time}. No exponent of $s$ depends on $k$ once $\varepsilon$ is fixed. The constants in the exponential factor are allowed to depend on the fixed field and accuracy of the base matrix algorithm, but not on $n,k,s$.
\end{proof}

\begin{corollary}[Numerical exponents]\label{cor:num}
The algorithm of Theorem~\ref{thm:main} using only Strassen's explicit matrix multiplication~\cite{Strassen} gives leading exponent $(\log_2 7)/6+\varepsilon=0.46789249\ldots+\varepsilon$. In particular, using a fixed sufficiently small $\varepsilon$ gives running time $2^{O(k)}n^{0.48k}S_0^{O(1)}$ over every field. By the square matrix multiplication bound $\omega_{\F}\le9/4$ of Amanov, van den Berg and Zuiddam~\cite{AvdBZ}, the bound becomes
\[
2^{O(k)}n^{(3/8+\varepsilon)k}S_0^{O(1/\varepsilon)}.
\]
For $\varepsilon=1/40$, this is $2^{O(k)}n^{2k/5}S_0^{O(1)}$.
\end{corollary}
The recent numerical upper bound is reported in~\cite{AvdBZ}. The symbolic MLC theorem and Strassen corollary~\cite{Strassen} are independent of it. The MLC theorem does not invoke a lower bound on the square exponent or a rectangular exponent estimate. For small $k$, the polynomial factors from circuit decomposition can dominate; the comparison is of leading coefficients of $k$ in the exponent, not a claim of practical speedup on every instance. The meet-in-the-middle algorithm of~\cite{BR} uses polynomial space. Here storing the coefficient and transform tables can take $n^{\Theta(k)}$ space. The algorithm accesses internal gates, so its cost is not a black-box query bound in the sense of~\cite[Theorem 6]{Pratt}.

\section{Applications to exact counting}\label{sec:apps}
We distinguish improvements over a specified earlier algorithm from claims of the best known algorithm for a problem. All bounds below count field operations unless otherwise stated. Write $\theta=\omega_\F+\eta$ for an admissible square exponent (or use an explicit base algorithm with its own exponent).

\subsection{Weighted set packings and hypergraph matchings}
Let $r\ge1$ and $\mathcal E\subseteq\binom{[n]}r$ have arbitrary weights $w(e)\in\F$. The task is to sum $\prod_{e\in M}w(e)$ over unordered matchings $M\subseteq\mathcal E$ of size $h$. This includes ordinary set packings and matchings of an $r$-uniform hypergraph. If $rh>n$ the answer is zero; otherwise assume $rh\le n$, and extend weights by zero to missing hyperedges. For $h=0,1$ use the empty-packing value or sum the input weights. For $h=2$, for two weight functions $a,b$ on $r$-sets the disjoint ordered pair sum is $\sum_{S}(-1)^{|S|}H_a(S)H_b(S)$ by expanding $\prod_{i\in[n]}(1-x_i y_i)$. For unordered pairs, enumerate the minimum $x$ of the first edge and use this identity with $a$ supported on edges of minimum $x$ and $b$ on edges of minimum greater than $x$. Every disjoint pair of nonempty edges has distinct minima and contributes once, without division. This takes $2^{O(r)}n^{r+1}\poly(n,r)$ operations. In what follows assume $h\ge3$. Choose positive integers $h_1,h_2,h_3$ summing to $h$ and differing by at most one, and put $q=r\lceil h/3\rceil$.

\begin{proposition}[Division-free weighted packing algorithm]\label{prop:packing}
For $r\ge1$, $h\ge3$ and $rh\le n$, the weighted packing sum is computable over every fixed field in $2^{O(rh)}n^{\theta q/2+2}(n+r+h)^{O(1)}$ field operations. In particular, for fixed $r$ the leading exponent in $rh$ is $\theta/6$ with additive $O(r+1)$.
\end{proposition}
\begin{proof}
Order the vertices of the universe. Within each matching the minimum elements of the hyperedges are distinct, so sorting the edges by their minima canonically determines the three groups of $h_1,h_2,h_3$ edges. Enumerate the two cut minima $x<y$ (at most $n^2$ choices). For the first group use only edges with minimum at most $x$ and require an edge with minimum $x$; for the second group use minima in $(x,y]$ and require an edge with minimum $y$; for the third use minima greater than $y$.

For each restricted edge family, compute the weight of all packings with union exactly $S$ for $|S|\le q$. The recurrence is $F(\varnothing)=1$ and, for nonempty $S$,
\[
 F(S)=\sum_{e\subseteq S:\ \min S\in e,\ e\in\mathcal E'} w(e)F(S\setminus e).
\]
Every packing covering $S$ has a unique edge containing its smallest element, so the recurrence counts each unordered packing once. Use zero for impossible sizes. Computing the requirement of an edge with a specified minimum is accomplished by subtracting the table for the restricted family with all edges of that minimum removed. The tables for the three groups are retained on sizes $rh_1,rh_2,rh_3$ respectively. They can be built in $2^{O(q)}n^q\poly(n,r,h)$ operations by enumerating subsets of each $S$ and doing table lookups. Combine the three tables by Theorem~\ref{thm:wdt}. Disjointness enforces a matching; each matching determines its unique cut pair, so summing over $x,y$ is exact. No division by a factorial or multinomial coefficient is needed. The stated bound follows from $\theta\ge2$.
\end{proof}
BKK~\cite{BKK} count ordered packings over the integers (divide by $h!$ to obtain unordered packings when $r\ge1$). Their analysis~\cite{BKK} gave a general leading exponent $0.454704rh$ (for a number of edges divisible by three). Our bound replaces this by $\omega_\F rh/6$ up to slack and rounding, and uses a direct canonical split over all fields. Using the estimates $\omega\le9/4$ and $\alpha\ge1/2$ in~\cite{AvdBZ}, the leading coefficient of our bound is $3/8$ up to accuracy slack, compared with $4/9$ in the general BKK theorem~\cite{BKK} evaluated with the improved dual exponent. This comparison concerns the general packing algorithm of BKK~\cite{BKK}. For $r=2$ the problem is ordinary graph matching; homomorphism methods discussed below have much smaller leading exponents for unweighted instances. Also, algorithms exponential in the universe size may dominate when $rh$ is large relative to $n$.

\subsection{Weighted simple paths: a direct three-part algorithm}
For a directed or undirected graph, allow arbitrary field weights on the vertex and edge choices, even depending on their positions in the path. We count ordered injective vertex sequences $(v_1,\ldots,v_k)$ with the required adjacency. If $k>n$ the answer is zero; hence we may restrict to $k\le n$. The general MLC theorem applies to the walk-generating circuit, but a direct approach removes the $1/\varepsilon$ dependence from the polynomial overhead.

\begin{proposition}[Weighted paths and cycles]\label{prop:path}
For any fixed field $\F$ and accuracy $\eta>0$, the weighted sum of ordered injective embeddings of a path on $k$ vertices can be computed in
\[
 2^{O(k)}n^{(\omega+\eta)\lceil(k-2)/3\rceil/2+O(1)}
\]
field operations for $k\ge5$. An analogous bound for cycles is $2^{O(k)}n^{(\omega+\eta)\lceil(k-3)/3\rceil/2+O(1)}$ for $k\ge6$. For smaller patterns use direct enumeration.
\end{proposition}
\begin{proof}
For $k\ge5$, select two separator positions so that the other $k-2$ positions form three consecutive nonempty intervals of sizes differing by at most one; let $q=\lceil(k-2)/3\rceil$. Enumerate distinct images $x,y$ of the two separator vertices. For each interval and each subset $S\subseteq[n]\setminus\{x,y\}$ of its prescribed size, compute the weighted sum of bijective placements of the interval on $S$, including incident edges to its fixed separator neighbors. A standard subset DP with state (used subset, last vertex) does this: extend the last vertex to an unused vertex, multiply by the next edge and vertex weights, and enforce the fixed boundary edges at the appropriate ends. The cost across all sets of size at most $q$ is $2^{O(k)}n^q\poly(n,k)$; one may independently run the DP on each $S$. Multiply the weighted disjoint-triple sum of the three tables by the weights of the separators and add over $x,y$. Each injective path has exactly one separator guess and one triple of support sets. For smaller $k$ direct enumeration suffices. Thus the arithmetic bound is
\begin{equation}\label{eq:pathbound}
 2^{O(k)}n^{(\omega_\F+\eta)\lceil(k-2)/3\rceil/2+O(1)}.
\end{equation}
This gives a transparent weighted, characteristic-independent alternative to BKK's three-part path algorithm~\cite{BKK} and improves its leading exponent using the recent square exponent estimate in~\cite{AvdBZ}. For cycles choose three separator positions so that the three remaining intervals have sizes differing by at most one, and enumerate distinct separator images. The same subset DP and disjoint-triple combination apply. The extra guess costs at most a factor $n$ compared with the path algorithm, giving the stated bound with $\lceil(k-3)/3\rceil$. Ordered embeddings are counted directly in any characteristic.\end{proof}
 For unweighted undirected paths as unlabeled copies, divide by $2$ over $\mathbb Q$ for $k\ge2$; for cycles divide by $2k$ for $k\ge3$. Such division is not valid in every characteristic.

\subsection{Trees, forests, and bounded-treewidth patterns}
For a fixed rooted pattern tree $H$ on $k$ vertices, allow a weight $a_u(i)$ for mapping each pattern vertex $u$ to host vertex $i$, and $b_{uv}(i,j)$ for mapping each pattern edge $uv$ to an ordered pair of host vertices. Nonedges have no constraint, and impossible choices have weight zero. \begin{proposition}[Tree and bounded-treewidth embeddings]\label{prop:tree}
Let $H$ have $k\le n$ vertices and a given nice tree decomposition of width $d$ with $\poly(k)$ bags. With the vertex- and edge-specific field weights described above, the sum of weights of injective embeddings is deterministically computable in
\[
 2^{O(k)}n^{(\omega/6+\varepsilon)k+O((d+1)/\varepsilon)}
\]
field operations, for fixed $0<\varepsilon\le1$. For trees and forests in particular the additive exponent is $O(1/\varepsilon)$.
\end{proposition}
\begin{proof}
Define $F_{u,i}$ for each rooted subtree by
\[
 F_{u,i}(\mathbf x)=a_u(i)x_i\prod_{v\text{ child of }u}\left(\sum_{j=1}^n b_{uv}(i,j)F_{v,j}(\mathbf x)\right).
\]
The sum over $i$ at the root is the weighted homomorphism polynomial, with circuit size $O(kn^2)$. Its degree is $k$ and a monomial is squarefree exactly when the map is injective. Theorem~\ref{thm:main} therefore counts weighted injective tree embeddings in $2^{O(k)}n^{(\omega_\F/6+\varepsilon)k+O(1/\varepsilon)}$ operations. Forests use a product of component polynomials. Unweighted subgraph copies over the rationals are obtained by dividing by $|\operatorname{Aut}(H)|$; in small characteristic the direct result concerns embeddings.

More generally, for a pattern with treewidth $d$, a given nice tree decomposition yields a homomorphism polynomial circuit with $\poly(k)n^{d+1}$ gates and wires (up to polynomial factors in $n,k$). Root the decomposition at an empty bag and take empty leaf bags. At a node with bag $B$, each entry fixes a map $B\to[n]$. Its polynomial sums maps on the union of bags in the subtree that extend this assignment, multiplying only variables for vertices already forgotten and weights designated within that subtree. Assign each unary or edge weight to exactly one node containing its incident vertices. An introduce step extends the bag assignment, a forget step sums over the image of the forgotten vertex and introduces its variable, and a join multiplies the child entries for the same bag assignment. At a join the subtrees share no pattern vertices outside the bag, by connectedness of vertex occurrences. Every vertex has a unique forget step towards the empty root, again by connectedness, so no variable is duplicated. Induction on the decomposition proves the stated invariant; at the root every vertex is forgotten and every weight has been included once. Applying MLC gives the bound
\[
 2^{O(k)}n^{(\omega_\F/6+\varepsilon)k+O((d+1)/\varepsilon)}.
\]
This works for position-specific weights and arbitrary field values, and is independent of the number of pattern edges in the leading coefficient for bounded $d$.\end{proof}
 It may be useful for dense bounded-treewidth patterns but no record claim is made without a comparison with pattern-specific quotient widths and other algorithms.

\subsection{Comparison with homomorphism counting}
Curticapean, Dell and Marx~\cite{CDM} obtain $m^{O(m)}n^{0.174m+o(m)}$ time for counting copies of a pattern with $m$ edges by expressing embeddings as a linear combination of homomorphism counts of quotient patterns. Gaspers's November 2026 preprint~\cite{Gaspers} reports an improved general pathwidth bound $7m/48+o(m)$ and the corresponding faster algorithm for $m$-edge patterns. Thus for ordinary paths, trees, cycles and matchings our exponent is not the best known: even the 2017 bound~\cite{CDM} is substantially smaller. Our alternatives have singly exponential dependence on $k$ for fixed accuracy, and use a different primitive. This does not by itself establish a uniformly smaller overall running time, and quotient-pattern DP can also be adapted to weighted embeddings by retaining the induced vertex and edge factors (including coincident factors under quotienting). Counting unlabeled copies over small characteristic requires separate care about automorphism divisions. We do not claim novelty merely for supporting weighted paths or trees.

\begin{center}
\small
\begin{tabularx}{\textwidth}{@{}p{.27\textwidth}p{.33\textwidth}X@{}}
\toprule
Problem & Leading exponent of $n$ in this work & Comparison\\
\midrule
Arbitrary explicit triples & $(\omega+\eta)\ell/2+O(1)$ & Improves the general BKK bound~\cite{BKK} with recent matrix multiplication estimates~\cite{AvdBZ}\\
General circuit MLC & $(\omega/6+\varepsilon)k$ & Improves the leading $k/2$ dependence~\cite{ACDM,Pratt,BR}\\
$r$-uniform packings, $h$ edges & $(\omega+\eta)rh/6+O(r+1)$ & Improves the general BKK benchmark~\cite{BKK,AvdBZ}\\
Paths, cycles on $k$ vertices & $(\omega+\eta)k/6+O(1)$ & Ordinary unweighted counting has a smaller leading exponent in~\cite{CDM}\\
Trees, forests on $k$ vertices & $(\omega/6+\varepsilon)k+O(1/\varepsilon)$ & Ordinary unweighted counting has a smaller leading exponent in~\cite{CDM}\\
Graph matchings, $h$ edges & $(\omega+\eta)h/3+O(1)$ & Ordinary unweighted counting has a smaller leading exponent in~\cite{CDM}\\
\bottomrule
\end{tabularx}
\end{center}
For simplicity the table suppresses parameter-dependent factors; the MLC algorithm has polynomial dependence on circuit size and uses nonpolynomial space. The path algorithm has additive $O(1)$ for fixed accuracy, as in~\eqref{eq:pathbound}. All improvements stated against BKK~\cite{BKK} concern the general rather than the special $q=2,3,4$ bounds.

\subsection{Bit complexity for combinatorial counts}\label{sec:bits}
The direct weighted-triple algorithm and the direct packing and path constructions also yield bit-complexity bounds over $\mathbb Q$ for integer weights of at most $L$ bits. Fix a rational bilinear base multiplication algorithm achieving exponent $\omega_{\mathbb Q}+\eta$ (or an explicit rational routine). In a recursive product the depth is $O(\log N)$ for side length $N$. Each level's linear combinations involve a constant number of fixed rational constants. Using a common denominator of those constants, denominators and numerator magnitudes acquire at most $O(\log N)$ additional bits along any root-to-leaf path of the linear pre- and postprocessing. The leaf products multiply two such linear forms. The zeta transforms, subset DP tables and final scalar sums add only $O(rh\log n+rhL)$ bits for packings (and $O(k\log n+kL)$ for paths) to a polynomial bound on intermediate bit lengths: the values count at most $n^{rh}$ or $n^k$ products of the prescribed weights in each table, and the witness sum contains at most $n^{O(rh)}$ or $n^{O(k)}$ terms. For explicit weighted triples themselves, the zeta transforms sum at most $2^{O(\ell)}n^\ell$ input weights, the witness enumeration has at most $2^{O(\ell)}n^{3\ell/2}$ terms, and the fixed-base linear transformations have depth $O(\ell\log n)$. A common fixed denominator at each recursion level bounds the intermediate lengths by $\poly(L,\ell,\log n)$ bits. The fixed-base recursion for the applications uses depth $O(q\log n)$; exact rational arithmetic with these bounded bit lengths has polynomial overhead in $rh,L,\log n$ (or $k,L,\log n$). Therefore the leading exponent for these direct integer-counting applications is preserved, up to the usual slack and polynomial overhead. This argument does not provide a general bit-complexity bound for arbitrary input arithmetic circuits, which may compute constants of exponentially large bit length by repeated squaring.

\section{AI assistance}\label{sec:ai}
The author used OpenAI's ChatGPT to develop algorithms and proofs, analyse running times, explore applications, review related work, and draft and revise the manuscript. The author also used Anthropic's Claude to check mathematical arguments. The author takes full responsibility for the content of this paper.

\bibliographystyle{unsrt}
\bibliography{Weighted_Disjoint_Triples}
\end{document}